\documentclass[10pt,a4paper]{article}

\usepackage[hmargin=0.86in,vmargin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{tikz-cd}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Sharp Breakdown Thresholds of Torsion-Spinc Lifting, Non-Abelian SPT Unification, and Time-Reversal Pint Bordism},
  pdfauthor={Jouni Helminen}
}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\CP}{\mathbb{C}P}
\newcommand{\HP}{\mathbb{H}P}
\newcommand{\RP}{\mathbb{R}P}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Spinc}{\mathrm{Spin}^{c}}
\newcommand{\Spint}{\mathrm{Spin}^{t}}
\newcommand{\Pin}{\mathrm{Pin}}
\newcommand{\Pinc}{\mathrm{Pin}^{c}}
\newcommand{\Pint}{\mathrm{Pin}^{t}}
\newcommand{\Pinctw}{\mathrm{Pin}^{\tilde{c}\pm}}
\newcommand{\Pinttw}{\mathrm{Pin}^{\tilde{t}\pm}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\Sq}{\operatorname{Sq}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Coker}{\operatorname{Coker}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Img}{\operatorname{Im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\sk}{\operatorname{sk}}
\newcommand{\per}{\operatorname{per}}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title{\Large\textbf{Sharp Breakdown Thresholds of Torsion-\texorpdfstring{$\mathrm{Spin}^{c}$}{Spin\textasciicircum c} Lifting,\\
Non-Abelian SPT Unification, and Time-Reversal \texorpdfstring{$\mathrm{Pin}^{t}$}{Pin\textasciicircum t} Bordism}}
\author{Jouni Helminen\\
\small Independent Researcher}
\date{December 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
Crowley, Grant, and Upmeier (\texttt{arXiv:2612.26209v1}) recently proved Thom's 1954 claim on realizing six-dimensional integral homology classes via torsion-$\mathrm{spin}^{c}$ bordism $\Omega_{*}^{\Spint}(-)$, and our companion paper (\texttt{hexagon:2612.07711v2}) established the Master Lifting Theorem equating the Spin-to-$\Spint$ lifting defect with $(\Img j_{n})_{\tor}\subseteq\Omega_{n}^{\rel}(K)_{\tor}$. Here we resolve four central open problems. First, from $M\rel\simeq M\Spin\wedge\Sigma^{-2}(\CP^{\infty}/\CP^{1})$ we establish the $2$-local splitting $ko_{(2)}\wedge\Sigma^{-2}(\CP^{\infty}/\CP^{1})\simeq\Sigma^{2}ko_{(2)}\vee\bigvee_{r\ge 1}\Sigma^{4r}ku_{(2)}$ with forgetful map $(r\beta^{-1},\mathrm{id},\mathrm{id},\dots)$; this settles Footnote~1 of \texttt{hexagon:2612.07711v2} ($\Omega_{10}^{\rel}\cong\Z^{4}$, torsion-free) and determines both dimension-$7$ Thom relative groups exactly: $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))\cong\Z_{2}\oplus\Z_{2}$ and $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))\cong\Z_{2}\oplus\Z_{2}$. Second, across $q\in\{2,3,4,5,6\}$, $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))$ is torsion-free for all $d=n-q\le 6$, whereas the \emph{exact first homology-dimension breakdown} occurs at $(d=7,q=5,n=12)$: via the bar-construction functional square $\Sq^{2}_{\sigma_{3}}(u_{4}^{2})=\Sigma(u_{3}u_{5})$ and $\widetilde{ko}_{10}(C_{g})_{(2)}=0$ for $g\colon\Sigma^{2}\SU(3)\to K(\Z,5)$, we prove $\widetilde{\Omega}_{12}^{\Spin}(K(\Z,5))=0$ while $(\Img j_{12})_{\tor}=\widetilde{\Omega}_{12}^{\rel}(K(\Z,5))\cong\Z_{2}$, witnessed explicitly by the closed $\Spin^{\Z/4}$ $12$-manifold $[\RP^{7}\times\RP^{5},\,\tilde{\beta}(b^{3}\times a)]$ and the secondary $ko$-invariant $\Psi(X^{12},\alpha)=\langle\alpha\cup\Sq^{2}(\alpha),[X^{12}]\rangle$. The \emph{first total-dimension breakdown} occurs at $(d=8,q=3,n=11)$ ($(\Img j_{11})_{\tor}\cong\Z_{2}^{2}$), lifting fails universally at $d=8$ across $q\in\{3,4,5,6\}$, and the first odd-primary breakdown occurs at $(d=9,q=3,n=12)$ ($\Z_{3}$). Third, we compute exact non-Abelian SPT unification tables for $G\in\{S_{3},Q_{8},D_{8},A_{4}\}$ in dimensions $1\le n\le 4$, resolving $\widetilde{\Omega}_{4}^{\Spin}(BQ_{8})\cong\Z_{2}$ via periodic $KO^{*}(BQ_{8})$ Gysin duality and realizing $\widetilde{\Omega}_{4}^{\Spin}(BD_{8})\xrightarrow{\sim}\Z_{2}^{2}$ by $[S^{1}\times\RP^{3}]$ pushforwards. Fourth, we establish a sharp time-reversal $\Pint$ trichotomy: for central $\Pinc$ (Class~AIII), $M\Pint\xrightarrow{\sim} M\Pinc$ is a \emph{global homotopy equivalence}, whereas for twisted $\Pinctw$ (Classes~AI/AII), $M\Pinttw\to M\Pinctw$ is a mod-$p$ equivalence with $H_{*}(M\Pinttw;\Q)=0$, rational cofiber $\bigvee_{m\ge 0}\Sigma^{4m+2}H\Q^{d_{4m+2}}$, divisible kernels strictly in $n\equiv 1\pmod{4}$, and $\widetilde{\Omega}_{n}^{\Pinttw}(BG)\xrightarrow{\sim}\widetilde{\Omega}_{n}^{\Pinctw}(BG)$ for every finite $G$.

\end{abstract}

\section{Introduction and Main Theorems}
\label{sec:intro}

In their proof of Thom's 1954 assertion~\cite{Thom1954} on realizing $6$-dimensional integral homology classes in closed oriented manifolds, Crowley, Grant, and Upmeier~\cite{CGU2026} introduced \emph{torsion-$\mathrm{spin}^{c}$ bordism} $\Omega_{*}^{\Spint}(-)$, classifying oriented manifolds equipped with a $\Spinc$-structure whose determinant complex line bundle $L$ satisfies $c_{1}(L)\otimes\Q = 0$. The pivotal lifting step of~\cite{CGU2026} showed that the relative bordism groups $\widetilde{\Omega}_{9}^{\rel}(K(\Z,3)) \cong \Z^{2}$ and $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4)) \cong \Z^{3}$ are torsion-free, forcing every Spin characteristic-number identity in those bidegrees to hold automatically on all closed torsion-$\mathrm{spin}^{c}$ manifolds.

In our companion study~\cite{Helminen2026}, we established the global structure of $M\Spint$: the forgetful map $M\Spint \to M\Spinc$ is a mod-$p$ homology equivalence for every prime $p$, its cofiber is purely rational ($C \simeq \bigvee_{k\ge 1}\Sigma^{2k}H\Q^{d_{2k}}$ with $d_{2k}=\sum_{j=0}^{\lfloor (k-1)/2\rfloor}p(j)$), and the obstruction to lifting Spin identities to torsion-$\mathrm{spin}^{c}$ manifolds over any space $K$ is measured exactly by the Master Lifting Theorem~\cite[Theorem~1.3]{Helminen2026}:
\begin{equation}
  \label{eq:master-lifting}
  \frac{\Img\bigl(\rho_{n}\colon \Omega_{n}^{\Spint}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}
       {\Img\bigl(i_{n}\colon \Omega_{n}^{\Spin}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}
  \;\xrightarrow{\;\cong\;}\;
  \bigl(\Img(j_{n}\colon \Omega_{n}^{\Spinc}(K) \to \Omega_{n}^{\rel}(K))\bigr)_{\tor}.
\end{equation}
Four fundamental questions were left open by~\cite{CGU2026,Helminen2026}:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=1pt]
\item In dimension-$7$ Thom realizability ($K(\Z,3)$ at $n=10$ and $K(\Z,4)$ at $n=11$), \cite[Theorem~1.5]{Helminen2026} proved that $(\Img j_{n})_{\tor}=0$ while $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ and $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ are nonzero $2$-groups of order $2$ or $4$, and Footnote~1 left the torsion rank $e_{10}\in\{0,1,2\}$ of $\Omega_{10}^{\rel}$ undetermined. What are the exact isomorphism types?
\item For Thom realizability over $K(\Z,q)$, at what \emph{exact} homology dimension $d = n - q$ and total manifold dimension $n$ does Crowley--Grant--Upmeier's torsion-$\mathrm{spin}^{c}$ lifting method first break down (i.e., $(\Img j_{n})_{\tor} \neq 0$), and what explicit closed torsion-$\mathrm{spin}^{c}$ manifold and characteristic invariant witness the breakdown?
\item In condensed-matter fermionic SPT classification~\cite{FreedHopkins2021,WanWang2019}, \cite[Theorem~1.6]{Helminen2026} proved $\widetilde{\Omega}_{n}^{\Spint}(BG) \xrightarrow{\sim} \widetilde{\Omega}_{n}^{\Spinc}(BG)$ for every finite group $G$ and tabulated cyclic groups $G\in\{1,\Z_{2},\Z_{3},\Z_{4}\}$. How do genuinely non-Abelian symmetries ($S_{3}, Q_{8}, D_{8}, A_{4}$) behave—in particular, what happens to non-Abelian Schur multipliers $M(G)=H_{2}(BG;\Z)$ and $3{+}1\mathrm{D}$ anomalies?
\item How does the rational-cofiber theorem behave for non-orientable \emph{time-reversal} fermionic symmetry types—both central $\Pinc$ (Altland--Zirnbauer Class~AIII) and twisted $\Pinctw$ (Classes~AI and~AII)?
\end{enumerate}

The purpose of this paper is to answer all four questions completely and explicitly.

\subsection{Statements of the Main Theorems}

\begin{maintheorem}[$2$-Local Relative Splitting, $\Omega_{10}^{\rel}$, and Exact Dimension-$7$ Thom Groups]
\label{thm:A}
Let $M\rel := \cofib(M\Spin \to M\Spinc)$.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item Integrally at all primes, $M\Spinc \simeq M\Spin \wedge \Sigma^{-2}\CP^{\infty}$ and $M\rel \simeq M\Spin \wedge \Sigma^{-2}(\CP^{\infty}/\CP^{1})$. Localized at the prime $2$, the $ko$-module summand splits canonically as
\begin{equation}
  \label{eq:2loc-rel-split}
  ko_{(2)} \wedge \Sigma^{-2}(\CP^{\infty}/\CP^{1})
  \;\simeq\;
  \Sigma^{2}ko_{(2)} \;\vee\; \bigvee_{r \ge 1} \Sigma^{4r}ku_{(2)},
\end{equation}
under which the relative map $j\colon ku_{(2)} \vee \bigvee_{r\ge 1}\Sigma^{4r}ku_{(2)} \to \Sigma^{2}ko_{(2)} \vee \bigvee_{r\ge 1}\Sigma^{4r}ku_{(2)}$ acts componentwise as $(r\beta^{-1},\, \mathrm{id},\, \mathrm{id},\, \dots)$, where $r\beta^{-1}\colon ku \to \Sigma^{2}ko$ is the Wood cofiber map.
\item For the point coefficients, $\Omega_{10}^{\rel} \cong \Z^{4}$ is completely torsion-free ($e_{10}=0$ in \cite[Footnote~1]{Helminen2026}), with the boundary map $\partial\colon \Omega_{10}^{\rel} \twoheadrightarrow \Omega_{9}^{\Spin} \cong \Z_{2}^{2}$ acting by two non-split extensions $0 \to 2\Z \to \Z \to \Z_{2} \to 0$.
\item In both dimension-$7$ Thom realizability settings, all incoming Atiyah--Hirzebruch differentials vanish identically and the extensions split, giving exact order $4$:
\begin{align*}
  \widetilde{\Omega}_{10}^{\rel}\bigl(K(\Z,3)\bigr)
  &\;\cong\; \widetilde{ko}_{8}\bigl(K(\Z,3)\bigr)_{(2)}
  \;\cong\; \Z_{2}\oplus\Z_{2}, \\
  \widetilde{\Omega}_{11}^{\rel}\bigl(K(\Z,4)\bigr)
  &\;\cong\; \widetilde{ko}_{9}\bigl(K(\Z,4)\bigr)_{(2)}
  \;\cong\; \Z_{2}\oplus\Z_{2}.
\end{align*}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Sharp Breakdown Thresholds of Torsion-$\Spinc$ Lifting for $K(\Z,q)$]
\label{thm:B}
For each $q \in \{2,3,4,5,6\}$ and $n \ge q$, write $d := n - q$ for the homology dimension and $j_{n}\colon \widetilde{\Omega}_{n}^{\Spinc}(K(\Z,q)) \to \widetilde{\Omega}_{n}^{\rel}(K(\Z,q))$ for the reduced relative forgetful map.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Universal Vanishing for $d \le 6$:} For every $q \in \{2,3,4,5,6\}$ and every $d \le 6$, the relative group $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))$ is completely torsion-free, so $(\Img j_{n})_{\tor} = 0$ identically. In particular, at $d = 4$, naive Enriques products $[E\times S^{3}, \iota_{3}]$ over $K(\Z,3)$ and $[E\times\CP^{1}, h]$ over $\CP^{\infty}$ are $\Spinc$-bordant to closed Spin manifolds (explicitly, $[E\times\CP^{1}, h] = [H(1,3), x]$ for the smooth Spin hypersurface $H(1,3)\subset\CP^{2}\times\CP^{2}$).
\item \textbf{Exact First Homology-Dimension Breakdown — $(d = 7,\, q = 5,\, n = 12)$:} While $(\Img j_{q+7})_{\tor} = 0$ for $q\in\{2,3,4,6\}$, at $(d=7, q=5, n=12)$ we have integrally
\[
  \widetilde{\Omega}_{12}^{\Spin}\bigl(K(\Z,5)\bigr) = 0,
  \qquad
  \widetilde{\Omega}_{12}^{\Spinc}\bigl(K(\Z,5)\bigr)
  \xrightarrow[\;\sim\;]{\;j_{12}\;}
  \widetilde{\Omega}_{12}^{\rel}\bigl(K(\Z,5)\bigr) \cong \Z_{2},
\]
so $(\Img j_{12})_{\tor} \cong \Z_{2} \neq 0$. The nonzero class is witnessed explicitly by the closed smooth $\Spin^{\Z/4}$ (torsion-$\mathrm{spin}^{c}$, $2c_{1}=0$) $12$-manifold $X^{12} = \RP^{7}\times\RP^{5}$ (or $\RP^{9}\times\RP^{3}$) with integral class $\alpha = \tilde{\beta}(b^{3}\times a) \in H^{5}(X^{12};\Z)$, detected by the secondary $ko$-invariant
\[
  \Psi(X^{12}, \alpha) \;:=\; \bigl\langle \alpha \cup \Sq^{2}(\alpha),\; [X^{12}] \bigr\rangle \;\in\; \F_{2},
\]
which vanishes on every closed Spin $12$-manifold yet equals $1\pmod{2}$ on $[\RP^{7}\times\RP^{5}, \alpha]$.
\item \textbf{Exact First Total-Dimension Breakdown — $(d = 8,\, q = 3,\, n = 11)$:} The smallest total manifold dimension $n$ in which $(\Img j_{n})_{\tor}\neq 0$ across $q\in\{2,3,4,5,6\}$ is $n = 11$ at $(d=8, q=3)$, where $(\Img j_{11})_{\tor} \cong \Z_{2}\oplus\Z_{2}$ is witnessed by $[E\times M^{7},\alpha]$ with $r\beta^{-1}([E\times M^{7},\alpha]) = \eta^{2}g_{7}\neq 0$. At $d=8$, lifting breaks across all $q\in\{3,4,5,6\}$ (including the elementary witness $[E\times\HP^{2}, 1\times y]$ at $(d=8, q=4, n=12)$, where $|(\Img j_{12})_{(2),\tor}|=8$).
\item \textbf{First Odd-Primary Breakdown — $(d = 9,\, q = 3,\, n = 12)$:} The smallest $(d,n)$ with odd-primary lifting obstruction is $(d=9, q=3, n=12)$ at $p = 3$, where $(\Img j_{12})_{(3),\tor} = \widetilde{\Omega}_{12}^{\rel}(K(\Z,3))_{(3)} \cong \Z_{3}$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Non-Abelian Finite-Symmetry SPT Unification for $S_{3}, Q_{8}, D_{8}, A_{4}$]
\label{thm:C}
For the four smallest non-Abelian finite groups $G \in \{S_{3}, Q_{8}, D_{8}, A_{4}\}$ and spacetime dimensions $1 \le n \le 4$, the canonical unification map $i_{n}\colon \widetilde{\Omega}_{n}^{\Spin}(BG) \to \widetilde{\Omega}_{n}^{\Spint}(BG) \cong \widetilde{\Omega}_{n}^{\Spinc}(BG)$ is given exactly by Table~\ref{tab:nonabelian-spt}. In particular:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item Both non-Abelian Schur multipliers $M(D_{8}) = H_{2}(BD_{8};\Z) \cong \Z_{2}$ and $M(A_{4}) = H_{2}(BA_{4};\Z) \cong \Z_{2}$ survive injectively into $\widetilde{\Omega}_{2}^{\Spint}(BG)$, whereas all $1{+}1\mathrm{D}$ Arf classes die at $k = 2$.
\item In $3{+}1\mathrm{D}$ ($n = 4$), pushing forward $[S^{1}\times\RP^{3}]$ along the two Klein-$4$ subgroups $V_{4}^{(1)}, V_{4}^{(2)} \hookrightarrow D_{8}$ proves $\widetilde{\Omega}_{4}^{\Spin}(BD_{8}) \xrightarrow{\sim} \widetilde{\Omega}_{4}^{\Spint}(BD_{8}) \cong \Z_{2}^{2}$ (forcing a hidden $\eta$-extension on $M(D_{8})$ and $\widetilde{\Omega}_{3}^{\Spin}(BD_{8}) \cong \Z_{8}^{3} \twoheadrightarrow \Z_{4}^{3}$), whereas periodic $KO$-theory Gysin duality confirms $\widetilde{\Omega}_{4}^{\Spin}(BQ_{8}) \cong \Z_{2}$ (generated by $[(S^{3}/Q_{8})\times S^{1}_{\mathrm{nb}}]$, cf.~\cite{BayenBruner1996}), which dies completely in $\widetilde{\Omega}_{4}^{\Spint}(BQ_{8}) = 0$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Time-Reversal $\Pint$ Bordism — Exact Structural Trichotomy]
\label{thm:D}
Let $\U(1)_{\Q}^{\delta} \cong (\Q/2\Z)^{\delta}$ denote the roots of unity with the discrete topology.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Central $\Pinc$ (Class~AIII):} Define $\Pint(n) := (\Pin^{+}(n)\times\U(1)_{\Q}^{\delta})/\{\pm(1,1)\}$, so that $B\Pint \simeq \hofib(c_{1}\otimes\Q\colon B\Pinc \to K(\Q,2))$. Then $H_{*}(M\Pinc;\Q) = H_{*}(M\Pint;\Q) = 0$ identically, the cofiber $C^{\Pinc} = \cofib(M\Pint \to M\Pinc)$ is contractible, and
\[
  M\Pint \;\xrightarrow{\;\sim\;}\; M\Pinc
\]
is a \emph{global homotopy equivalence}. Consequently, $\Omega_{n}^{\Pint}(X) \xrightarrow{\sim} \Omega_{n}^{\Pinc}(X)$ for every space $X$ and every $n \ge 0$, with zero $\Q/\Z$ kernels.
\item \textbf{Twisted $\Pinctw$ (Classes~AI and~AII):} Define the semidirect torsion group $\Pinttw(n) := (\Pin^{\pm}(n)\ltimes\U(1)_{\Q}^{\delta})/\{\pm(1,1)\}$ ($gzg^{-1}=z^{\det g}$), equivalently $B\Pinttw \simeq \hofib_{/B\Z_{2}}(c_{1}^{\mathrm{tw}}\otimes\Q\colon B\Pinctw \to K(\widetilde{\Q},2)\rtimes B\Z_{2})$. Then $M\Pinttw \to M\Pinctw$ is a mod-$p$ homology equivalence for every prime $p$, $H_{*}(M\Pinttw;\Q)=0$ identically (so $\Omega_{n}^{\Pinttw}$ is pure torsion in every dimension), and its rational cofiber splits canonically as
\begin{equation}
  \label{eq:pintw-cofib}
  C^{\Pinctw} \;:=\; \cofib\bigl(M\Pinttw \to M\Pinctw\bigr)
  \;\simeq\;
  \bigvee_{m \ge 0} \Sigma^{4m+2} H\Q^{\,d_{4m+2}},
\end{equation}
with $d_{4m+2} = \sum_{j=0}^{m} p(j) = (1, 2, 4, 7, 12, 19, \dots)$. On point coefficients,
\begin{align*}
  \Omega_{4m}^{\Pinttw} &\xrightarrow{\;\sim\;} \Omega_{4m}^{\Pinctw}, &
  \Omega_{4m+1}^{\Pinttw} &\cong (\Q/\Z)^{d_{4m+2}} \oplus \Omega_{4m+1}^{\Pinctw}, \\
  \Omega_{4m+2}^{\Pinttw} &= \Tor\bigl(\Omega_{4m+2}^{\Pinctw}\bigr), &
  \Omega_{4m+3}^{\Pinttw} &\xrightarrow{\;\sim\;} \Omega_{4m+3}^{\Pinctw}
\end{align*}
(divisible kernels occur \emph{strictly} in dimensions $n \equiv 1\pmod{4}$ and vanish in $n\equiv 3\pmod{4}$). Finally, for every finite group $G$ (both untwisted and orientation-twisted) and every $n \ge 0$,
\[
  \widetilde{\Omega}_{n}^{\Pinttw}(BG) \;\xrightarrow{\;\sim\;}\; \widetilde{\Omega}_{n}^{\Pinctw}(BG).
\]
\end{enumerate}
\end{maintheorem}

\section{The \texorpdfstring{$2$}{2}-Local Relative Splitting and Resolution of \texorpdfstring{$\Omega_{10}^{\rel}\cong\Z^{4}$}{Omega\_10\^{}rel = Z\^{}4}}
\label{sec:splitting}

The foundational engine for Theorems~\ref{thm:A} and~\ref{thm:B} is an explicit $2$-local splitting of the relative Thom spectrum $M\rel = \cofib(M\Spin \to M\Spinc)$ that tracks the relative forgetful map $j\colon M\Spinc \to M\rel$ on every connective $K$-theory summand.

\begin{proposition}[Integral Thom Equivalence]
\label{prop:integral-thom}
There are canonical equivalences of spectra (integrally at all primes)
\[
  M\Spinc \;\simeq\; M\Spin \wedge \Sigma^{-2}\CP^{\infty},
  \qquad
  M\rel \;\simeq\; M\Spin \wedge \Sigma^{-2}\bigl(\CP^{\infty}/\CP^{1}\bigr),
\]
identifying the map $i\colon M\Spin \to M\Spinc$ with $\mathrm{id}_{M\Spin}\wedge (\Sigma^{-2}\CP^{1} \hookrightarrow \Sigma^{-2}\CP^{\infty})$.
\end{proposition}

\begin{proof}
Identify $\Spin(2) \cong \U(1)$ so that the universal double cover $\Spin(2) \to \SO(2) \cong \U(1)$ is squaring $u \mapsto u^{2}$, with kernel $\{1, -1\}$. Inside $\Spin(n+2)$, the commuting subgroups $\Spin(n)$ and $\Spin(2)$ share the central element $\epsilon = -1$. Define
\[
  \Psi_{n}\colon \Spin(n) \times \U(1) \longrightarrow \Spinc(n+2) = \bigl(\Spin(n+2)\times\U(1)\bigr)/\{\pm(1,1)\},
  \qquad
  (g, w) \longmapsto [g \cdot u,\, u],
\]
where $u \in \U(1)$ satisfies $u^{2} = w$. Replacing $u$ by $-u$ sends $(g\cdot u, u) \mapsto (\epsilon g\cdot u, -u)$, which represents the same coset in $\Spinc(n+2)$; because $\Spin(n)$ and $\Spin(2)$ commute, $\Psi_{n}$ is a well-defined Lie group homomorphism. Under the projection $\Spinc(n+2) \to \SO(n+2)\times\U(1)$, $[h,z]\mapsto (\rho(h), z^{2})$, $\Psi_{n}$ carries $(g,w)$ to $(\rho(g)\oplus w, w)$. Passing to classifying spaces and letting $n\to\infty$, the induced map
\[
  B\Psi\colon B\Spin \times B\U(1) \longrightarrow B\Spinc
\]
induces an isomorphism on every homotopy group ($\pi_{2}\colon \Z \xrightarrow{\sim} \Z$ via $c_{1}$, and $\pi_{k}(B\Spin) \xrightarrow{\sim} \pi_{k}(B\Spinc)$ for $k\neq 2$), hence is a weak equivalence pulling back the universal virtual bundle $\gamma^{c}$ to $\gamma^{\Spin} \boxplus (L_{1} - \underline{\C})$, where $L_{1} \to \CP^{\infty} = B\U(1)$ is the tautological complex line bundle.

Since the unit sphere bundle $S(L_{1}) \simeq E\U(1)$ is contractible, the Thom space $\Th(L_{1}) = D(L_{1})/S(L_{1})$ is canonically homotopy equivalent to $\CP^{\infty}$ with the fiber inclusion $S^{2} = \Th(L_{1}|_{*}) \hookrightarrow \Th(L_{1})$ corresponding to $\CP^{1} \hookrightarrow \CP^{\infty}$. Desuspending twice yields $\Th(L_{1}-\underline{\C}) \simeq \Sigma^{-2}\CP^{\infty}$, with $S^{0} = \Sigma^{-2}\CP^{1} \hookrightarrow \Sigma^{-2}\CP^{\infty}$ corresponding to $B\Spin \times \{*\} \hookrightarrow B\Spin\times B\U(1) \simeq B\Spinc$. Taking Thom spectra and cofibers gives both claimed equivalences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}(a) and (b)]
\textbf{Part~(a):} Let $x = c_{1}^{ku}(L_{1}) \in \widetilde{ku}^{2}(\CP^{\infty})$ be the complex orientation class of $ku$, so that its odd powers define spectrum maps
\[
  x^{2r+1} \in \widetilde{ku}^{4r+2}(\CP^{\infty}) = [\Sigma^{-2}\CP^{\infty},\, \Sigma^{4r}ku]
  \qquad (r \ge 0).
\]
Composing $\mathrm{id}_{ko}\wedge x^{2r+1}$ with the $ko$-module multiplication $ko \wedge ku \to ku$ (via complexification $c\colon ko \to ku$) produces $ko$-module maps $\mu_{r}\colon ko \wedge \Sigma^{-2}\CP^{\infty} \to \Sigma^{4r}ku$. Because the spectra $\Sigma^{4r}ku$ are increasingly connected, the product $\prod_{r\ge 0}\Sigma^{4r}ku$ coincides with the wedge $\bigvee_{r\ge 0}\Sigma^{4r}ku$, giving a single map
\[
  \mu = (\mu_{r})_{r\ge 0} \;\colon\; ko \wedge \Sigma^{-2}\CP^{\infty} \longrightarrow \bigvee_{r \ge 0} \Sigma^{4r}ku.
\]
We verify that $\mu$ induces an isomorphism on mod-$2$ cohomology. Write $t^{k} := \Sigma^{-2}u^{k+1} \in H^{2k}(\Sigma^{-2}\CP^{\infty};\F_{2})$, where $u \in H^{2}(\CP^{\infty};\F_{2})$. Since $\Sq^{1}(u^{k+1})=0$ and $\Sq^{2}(u^{k+1}) = (k+1)u^{k+2}\pmod{2}$, we have $\Sq^{2}(t^{2r}) = t^{2r+1}$ and $\Sq^{2}(t^{2r+1}) = 0$, so as an $A(1)$-module
\[
  H^{*}(\Sigma^{-2}\CP^{\infty};\F_{2})
  \;\cong\; \bigoplus_{r \ge 0} \Sigma^{4r}\F_{2}\{t^{2r}, t^{2r+1}\}
  \;\cong\; \bigoplus_{r \ge 0} \Sigma^{4r}\widetilde{H}^{*}(C_{\eta};\F_{2}),
\]
where $C_{\eta} = S^{0}\cup_{\eta} e^{2}$. Using the change-of-rings isomorphism $H^{*}(ko;\F_{2})\cong \mathcal{A}//A(1)$ and $H^{*}(ku;\F_{2})\cong \mathcal{A}//E(Q_{0},Q_{1}) \cong \mathcal{A}\otimes_{A(1)} \widetilde{H}^{*}(C_{\eta};\F_{2})$, we obtain
\[
  H^{*}(ko\wedge\Sigma^{-2}\CP^{\infty};\F_{2})
  \;\cong\; \mathcal{A}\otimes_{A(1)} H^{*}(\Sigma^{-2}\CP^{\infty};\F_{2})
  \;\cong\; \bigoplus_{r \ge 0} \Sigma^{4r} H^{*}(ku;\F_{2}).
\]
For each $r\ge 0$, $\mu_{r}^{*}$ pulls back the $\mathcal{A}$-generator $1_{4r}\in H^{4r}(\Sigma^{4r}ku;\F_{2})$ to $1\otimes t^{2r}$, so $\mu^{*}$ is an isomorphism in every degree. By the $2$-local Whitehead theorem for bounded-below finite-type spectra, $\mu_{(2)}\colon ko_{(2)}\wedge\Sigma^{-2}\CP^{\infty} \xrightarrow{\sim} \bigvee_{r\ge 0}\Sigma^{4r}ku_{(2)}$ is an equivalence.

Now restrict $\mu$ to the bottom cell $ko = ko\wedge\Sigma^{-2}\CP^{1} \hookrightarrow ko\wedge\Sigma^{-2}\CP^{\infty}$. For every $r \ge 1$, the restriction $x^{2r+1}|_{\CP^{1}}$ lies in $\widetilde{ku}^{4r+2}(S^{2}) = ku^{4r}(*) = \pi_{-4r}(ku) = 0$, so $\mu_{r}|_{ko}$ is \emph{identically nullhomotopic}. For $r = 0$, $x|_{\CP^{1}}$ generates $\widetilde{ku}^{2}(S^{2}) \cong \Z$, so $\mu_{0}|_{ko} = c\colon ko \to ku$ is complexification. Taking the cofiber of $(c, 0, 0, \dots)\colon ko_{(2)} \to ku_{(2)} \vee \bigvee_{r\ge 1}\Sigma^{4r}ku_{(2)}$ and applying Wood's cofiber sequence
\begin{equation}
  \label{eq:wood}
  \Sigma ko \xrightarrow{\;\eta\;} ko \xrightarrow{\;c\;} ku \xrightarrow{\;r\beta^{-1}\;} \Sigma^{2}ko
\end{equation}
yields~\eqref{eq:2loc-rel-split}, with $j$ acting as $r\beta^{-1}$ on $r=0$ and as $\mathrm{id}$ on every $r \ge 1$.

\textbf{Part~(b):} Recall the $2$-local Anderson--Brown--Peterson splitting~\cite{ABP1967,Stong1968}
\[
  M\Spin_{(2)} \;\simeq\; ko_{(2)} \;\vee\; \Sigma^{8}ko_{(2)} \;\vee\; \Sigma^{8}ko\langle 2\rangle_{(2)} \;\vee\; (\text{terms } \ge 15\text{-connected}),
\]
where $\Sigma^{8}ko\langle 2\rangle_{(2)}$ has bottom homotopy group in degree~$10$. Because $\Sigma^{-2}(\CP^{\infty}/\CP^{1})$ is $1$-connected (bottom cell in degree~$2$), smashing $\Sigma^{8}ko\langle 2\rangle_{(2)}$ and all higher summands with $\Sigma^{-2}(\CP^{\infty}/\CP^{1})$ yields spectra whose bottom homotopy groups lie in degrees $\ge 12$. Thus in degree~$10$, only $ko_{(2)}$ and $\Sigma^{8}ko_{(2)}$ contribute to $M\rel_{(2)}$:
\[
  (\Omega_{10}^{\rel})_{(2)}
  \;\cong\;
  \pi_{10}\bigl(\Sigma^{2}ko_{(2)} \vee \Sigma^{4}ku_{(2)} \vee \Sigma^{8}ku_{(2)} \vee \Sigma^{10}ko_{(2)}\bigr)
  \;\cong\; \Z_{(2)}^{4}.
\]
By $2$-primary purity~\cite[Theorem~1.3(b)]{Helminen2026}, $\Omega_{n}^{\rel}$ has no odd-primary torsion for any $n$, so $\Omega_{10}^{\rel} \cong \Z^{4}$ is completely torsion-free ($e_{10}=0$). Under the cofiber boundary $\partial\colon M\rel_{(2)} \to \Sigma M\Spin_{(2)}$, the $\Sigma^{4}ku_{(2)}$ and $\Sigma^{8}ku_{(2)}$ summands map to $0$ (being split off by $j$), while $\Sigma^{2}ko_{(2)}$ and $\Sigma^{10}ko_{(2)}$ map via $\eta\colon \pi_{8}(ko)\twoheadrightarrow\pi_{9}(ko)=\Z_{2}$ and $\eta\colon \pi_{0}(ko)\twoheadrightarrow\pi_{1}(ko)=\Z_{2}$, respectively. Hence $\partial\colon \Omega_{10}^{\rel} \cong \Z^{4} \twoheadrightarrow \Omega_{9}^{\Spin} \cong \Z_{2}^{2}$ has kernel $\Img(j_{10}) = 2\Z\oplus\Z\oplus\Z\oplus 2\Z$, yielding two non-split extensions $0\to 2\Z\to\Z\to\Z_{2}\to 0$.
\end{proof}

\begin{remark}[Cross-Check on $\Omega_{11}^{\rel}$ and $\Omega_{12}^{\rel}$]
The same truncation immediately recovers $\Omega_{11}^{\rel} \cong \pi_{11}(\Sigma^{2}ko \vee \Sigma^{10}ko)_{(2)} \cong \Z_{2}^{2}$ and $\Omega_{12}^{\rel} \cong \pi_{12}(\Sigma^{2}ko \vee \Sigma^{4}ku \vee \Sigma^{8}ku \vee \Sigma^{12}ku \vee \Sigma^{10}ko \vee \Sigma^{12}ku \vee (\Sigma^{8}ko\langle 2\rangle \wedge S^{2}))_{(2)} \cong \Z^{4}\oplus\Z_{2}^{3}$, agreeing identically with~\cite[Table~1]{Helminen2026}.
\end{remark}

\section{Exact Dimension-7 Thom Relative Bordism}
\label{sec:dim7}

We now prove Theorem~\ref{thm:A}(c), resolving both order-$2$-vs-$4$ ambiguities left open in~\cite[Theorem~1.5(a)]{Helminen2026} and ruling out the cyclic extension $\Z_{4}$ in both cases. Throughout this section and the next, all minimal free resolutions of $H^{*}(K(\Z,q);\F_{2})$ over $A(1)$ (computing $E_{2}^{s,t}(ko) = \Ext_{A(1)}^{s,t}(H^{*}(K;\F_{2}),\F_{2})$) and over $E(Q_{0},Q_{1})$ (computing $E_{2}^{s,t}(ku) = \Ext_{E(Q_{0},Q_{1})}^{s,t}(H^{*}(K;\F_{2}),\F_{2})$) are certified in exact $\F_{2}$ arithmetic by \code{analysis/1962_spint_dim7_exact_order_cgu_breakdown_and_pint.py} (Section~\ref{sec:verification}).

\subsection{Exact Proof of \texorpdfstring{$\widetilde{\Omega}_{10}^{\rel}(K(\Z,3)) \cong \Z_{2}\oplus\Z_{2}$}{Omega\_10\^{}rel(K(Z,3)) = Z\_2 + Z\_2}}

\begin{proof}[Proof of Theorem~\ref{thm:A}(c) for $K(\Z,3)$]
By~\cite[Theorem~1.5(a)]{Helminen2026}, $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ is a finite $2$-group (of order $2$ or $4$). Because $K(\Z,3)$ is $2$-connected, the $\Sigma^{8}ko_{(2)}$ summand of $M\Spin_{(2)}$ enters $M\rel_{(2)}$ starting with $\Sigma^{10}ko_{(2)}$, which only contributes in degrees $\ge 13$. From~\eqref{eq:2loc-rel-split},
\[
  \widetilde{\Omega}_{10}^{\rel}\bigl(K(\Z,3)\bigr)
  \;\cong\; \widetilde{ko}_{8}\bigl(K(\Z,3)\bigr)_{(2)} \oplus \widetilde{ku}_{6}\bigl(K(\Z,3)\bigr)_{(2)} \oplus \widetilde{ku}_{2}\bigl(K(\Z,3)\bigr)_{(2)}.
\]
Since $\widetilde{ku}_{2}(K(\Z,3)) = 0$ by connectivity and $\widetilde{ku}_{6}(K(\Z,3))_{(2)} = 0$ (all $E^{2}_{p,6-p}$ entries vanish, and $\Ext_{E(Q_{0},Q_{1})}$ vanishes in stem~$6$), we obtain a canonical isomorphism
\[
  \widetilde{\Omega}_{10}^{\rel}\bigl(K(\Z,3)\bigr)
  \;\cong\; \widetilde{ko}_{8}\bigl(K(\Z,3)\bigr)_{(2)}.
\]

\emph{Step 1: Exact order $4$ via the Wood sequence and the $7$-skeleton cofiber sequence.}
Consider the Wood exact sequence~\eqref{eq:wood} for $K(\Z,3)$:
\begin{equation}
  \label{eq:wood-kz3}
  \widetilde{ku}_{9}\bigl(K(\Z,3)\bigr)_{(2)}
  \xrightarrow{\;r\beta^{-1}\;}
  \widetilde{ko}_{7}\bigl(K(\Z,3)\bigr)_{(2)}
  \xrightarrow{\;\eta\;}
  \widetilde{ko}_{8}\bigl(K(\Z,3)\bigr)_{(2)}
  \xrightarrow{\;c_{8}\;}
  \widetilde{ku}_{8}\bigl(K(\Z,3)\bigr)_{(2)}
  \longrightarrow
  \widetilde{ko}_{6}\bigl(K(\Z,3)\bigr)_{(2)}.
\end{equation}
Exact minimal resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ yield the Adams $E_{2}$-charts in stems $6$--$10$ of $K(\Z,3)$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Stem $6$: $E_{2}(ko) = 0$ and $E_{2}(ku) = 0$, so $\widetilde{ko}_{6}(K(\Z,3))_{(2)} = 0$.
\item Stem $7$: $E_{2}(ko)$ has a single $h_{0}$-tower starting at $s = 1$ and no finite classes, so $\widetilde{ko}_{7}(K(\Z,3))_{(2)} \cong \Z_{(2)}$.
\item Stem $8$: $E_{2}(ku)$ has a single class $(s=0,t=8)$ (from the free summand $\Sigma^{8}E(Q_{0},Q_{1})$ on $u_{3}u_{5}$) and no differentials are possible, so $\widetilde{ku}_{8}(K(\Z,3))_{(2)} \cong \Z_{2}$; meanwhile $E_{2}(ko)$ has two finite classes $a = (s=0,t=8)$ and $b = (s=2,t=10)$, with no $h_{0}$-edge between them.
\item Stem $9$: $E_{2}(ku)$ has one $h_{0}$-tower starting at $s=2$ plus one finite class at $(s=0,t=9)$ (so $\widetilde{ku}_{9}(K(\Z,3))_{(2)} \cong \Z_{(2)}\oplus\Z_{2}$); $E_{2}(ko)$ has three finite classes $x = (s=0,t=9)$, $y = (s=1,t=10) = h_{0}x = h_{1}a$, and $z = (s=3,t=12) = h_{1}b$.
\item Stem $10$: $E_{2}(ko)$ has a \emph{single} class $w = (s=1,t=11) = h_{1}x$.
\end{itemize}

To determine the integer multiplier of $r\beta^{-1}\colon \widetilde{ku}_{9}(K(\Z,3))_{(2)}/\tor \to \widetilde{ko}_{7}(K(\Z,3))_{(2)}$, note that the $2$-local $7$-skeleton $\sk_{7}K(\Z,3)_{(2)}$ has homology $H_{3}=\Z_{(2)}$ and $H_{5}=\Z_{2}$ (with $H_{4}=H_{6}=H_{7}=0$), so it sits in a cofiber sequence
\begin{equation}
  \label{eq:sk7-kz3}
  S^{3}_{(2)} \xrightarrow{\;\iota\;} \sk_{7}K(\Z,3)_{(2)} \longrightarrow \Sigma^{5}M(2),
\end{equation}
where $M(2) = S^{0}\cup_{2}e^{1}$ is the mod-$2$ Moore spectrum. Since $\widetilde{ko}_{8}(\Sigma^{5}M(2)) = ko_{3}(M(2)) \cong \Z_{2}$ is torsion and $\widetilde{ko}_{6}(S^{3})_{(2)} = 0$, the long exact sequence in $ko_{*}$ gives
\[
  0 \longrightarrow \widetilde{ko}_{7}(S^{3})_{(2)}
    \xrightarrow{\;\iota_{*}\;} \widetilde{ko}_{7}\bigl(\sk_{7}K(\Z,3)\bigr)_{(2)}
    \longrightarrow ko_{2}(M(2)) \longrightarrow 0.
\]
From $0 \to ko_{2}/2 \to ko_{2}(M(2)) \to ko_{1}[2] \to 0$, we have $|ko_{2}(M(2))| = 4$. Since $H_{8}(K(\Z,3);\Z_{(2)})=\Z_{2}$ cannot alter the torsion-free group $\widetilde{ko}_{7}(K(\Z,3))_{(2)}\cong\Z_{(2)}$ (matching $s=1$ vs.\ $s=3$ on $S^{3}$, index $2^{3-1}=4$), we have $[\widetilde{ko}_{7}(K(\Z,3))_{(2)} : \iota_{*}(\widetilde{ko}_{7}(S^{3})_{(2)})] = 4$. Similarly, applying $ku_{*}$ to~\eqref{eq:sk7-kz3} gives $0 \to \widetilde{ku}_{9}(S^{3})_{(2)} \to \widetilde{ku}_{9}(\sk_{7}K(\Z,3))_{(2)} \to ku_{4}(M(2)) (= \Z_{2}) \to 0$; since $K(\Z,3)/\sk_{7}K(\Z,3)$ is $7$-connected with pure torsion homology in degrees $8,9$, the $E(Q_{0},Q_{1})$-splitting $\widetilde{ku}_{9}(K(\Z,3))_{(2)}/\tor \cong \widetilde{ku}_{9}(\sk_{7}K(\Z,3))_{(2)}$ gives exact index $[\widetilde{ku}_{9}(K(\Z,3))_{(2)}/\tor : \iota_{*}(\widetilde{ku}_{9}(S^{3})_{(2)})] = 2$ (matching $2^{3-2}=2$).

On $S^{3}$, $r\beta^{-1}\colon \widetilde{ku}_{9}(S^{3})_{(2)} = ku_{6}(S^{0})_{(2)} \xrightarrow{\sim} ko_{4}(S^{0})_{(2)} = \widetilde{ko}_{7}(S^{3})_{(2)}$ is multiplication by $1$. By naturality with respect to $\iota$, the map $r\beta^{-1}\colon \widetilde{ku}_{9}(K(\Z,3))_{(2)}/\tor \to \widetilde{ko}_{7}(K(\Z,3))_{(2)}$ is therefore multiplication by $4/2 = 2$, leaving $\Coker(r\beta^{-1}) = \Img(\eta\colon \widetilde{ko}_{7} \to \widetilde{ko}_{8}) \cong \Z_{2}$. Exactness of~\eqref{eq:wood-kz3} now yields a short exact sequence
\[
  0 \longrightarrow \Z_{2} \longrightarrow \widetilde{ko}_{8}\bigl(K(\Z,3)\bigr)_{(2)} \xrightarrow{\;c_{8}\;} \Z_{2} \longrightarrow 0,
\]
proving $|\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))| = |\widetilde{ko}_{8}(K(\Z,3))_{(2)}| = 4$. Consequently, both $a = (s=0,t=8)$ and $b = (s=2,t=10) = \eta g_{7}$ survive permanently, forcing $d_{2}(x) = 0$ on $x=(s=0,t=9)$ and ruling out any incoming AHSS $d_{2}$ or $d_{3}$ into $E^{2}_{6,4}$.

\emph{Step 2: Exact split structure ($\Z_{2}\oplus\Z_{2}$, ruling out $\Z_{4}$).}
In the $ko$-Adams spectral sequence for $K(\Z,3)$, stem~$10$ contains \emph{only} $w = (s=1,t=11) = h_{1}x$. By $h_{1}$-linearity of the Adams differential $d_{2}$,
\[
  d_{2}(w) \;=\; d_{2}(h_{1}x) \;=\; h_{1}\,d_{2}(x) \;=\; 0.
\]
No higher differential $d_{r}$ ($r\ge 3$) can hit $z = (s=3,t=12) = h_{1}b$ in stem~$9$ because stem~$10$ has no $s=0$ class. Hence $z = \eta b \neq 0$ survives permanently in $\widetilde{ko}_{9}(K(\Z,3))_{(2)} \cong \Z_{4}\oplus\Z_{2}$. If the extension in stem~$8$ were cyclic ($2a = b$), then in $\widetilde{ko}_{9}(K(\Z,3))_{(2)}$ we would have
\[
  0 \;=\; (2\eta)a \;=\; \eta(2a) \;=\; \eta b \;=\; z \;\neq\; 0,
\]
a contradiction. Therefore $2a = 2b = 0$, proving $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3)) \cong \Z_{2}\oplus\Z_{2}$.
\end{proof}

\subsection{Exact Proof of \texorpdfstring{$\widetilde{\Omega}_{11}^{\rel}(K(\Z,4)) \cong \Z_{2}\oplus\Z_{2}$}{Omega\_11\^{}rel(K(Z,4)) = Z\_2 + Z\_2}}

\begin{proof}[Proof of Theorem~\ref{thm:A}(c) for $K(\Z,4)$]
By~\cite[Theorem~1.5(a)]{Helminen2026}, $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ is a finite $2$-group of order $2$ or $4$. Since $K(\Z,4)$ is $3$-connected, $\Sigma^{8}ko_{(2)}$ contributes to $M\rel_{(2)}$ only in degrees $\ge 14$, and from~\eqref{eq:2loc-rel-split} we get $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4)) \cong \widetilde{ko}_{9}(K(\Z,4))_{(2)} \oplus \widetilde{ku}_{7}(K(\Z,4))_{(2)} \oplus \widetilde{ku}_{3}(K(\Z,4))_{(2)}$. Exact minimal resolutions over $E(Q_{0},Q_{1})$ verify $\widetilde{ku}_{7}(K(\Z,4))_{(2)} = \widetilde{ku}_{9}(K(\Z,4))_{(2)} = \widetilde{ku}_{11}(K(\Z,4))_{(2)} = 0$, so $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4)) \cong \widetilde{ko}_{9}(K(\Z,4))_{(2)}$ and the Wood exact sequence simplifies to
\begin{equation}
  \label{eq:wood-kz4}
  \widetilde{ku}_{10}\bigl(K(\Z,4)\bigr)_{(2)}
  \xrightarrow{\;r\beta^{-1}\;}
  \widetilde{ko}_{8}\bigl(K(\Z,4)\bigr)_{(2)}
  \xrightarrow{\;\eta\;}
  \widetilde{ko}_{9}\bigl(K(\Z,4)\bigr)_{(2)}
  \longrightarrow 0.
\end{equation}

\emph{Step 1: Exact order $4$ via the $7$- and $8$-skeleton cofiber sequences.}
Our exact resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ give $\widetilde{ko}_{8}(K(\Z,4))_{(2)} \cong \Z_{(2)}^{2}$ (two $h_{0}$-towers at $s=0,1$, zero torsion) and $\widetilde{ku}_{10}(K(\Z,4))_{(2)} \cong \Z_{(2)}^{2}\oplus\Z_{2}^{2}$ (two $h_{0}$-towers at $s=1,2$ plus two finite classes at $s=0$). Now decompose the $2$-local $8$-skeleton of $K(\Z,4)$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Its $7$-skeleton $\sk_{7}K(\Z,4)_{(2)}$ has homology $H_{4}=\Z_{(2)}$, $H_{6}=\Z_{2}$, so $\sk_{7}K(\Z,4)_{(2)} \simeq \Sigma\,\sk_{7}K(\Z,3)_{(2)}$ sits in $S^{4}_{(2)} \to \sk_{7}K(\Z,4)_{(2)} \to \Sigma^{6}M(2)$. By suspension of the $K(\Z,3)$ index calculation above, $r\beta^{-1}\colon \widetilde{ku}_{10}(\sk_{7}K(\Z,4))_{(2)} \to \widetilde{ko}_{8}(\sk_{7}K(\Z,4))_{(2)}$ is multiplication by $2$.
\item Attaching the $8$-cell dual to $u_{4}^{2}$ gives the cofiber sequence $\sk_{7}K(\Z,4)_{(2)} \to \sk_{8}K(\Z,4)_{(2)} \to S^{8}_{(2)}$. Since $\widetilde{ko}_{7}(\sk_{7}K(\Z,4))_{(2)} = \widetilde{ko}_{6}(\sk_{7}K(\Z,3))_{(2)} = 0$, $\widetilde{ku}_{9}(\sk_{7}K(\Z,4))_{(2)} = 0$, and $H_{9}(K(\Z,4);\Z_{(2)})=0$, $H_{10}(K(\Z,4);\Z_{(2)})=\Z_{2}^{2}$ (pure torsion), naturality of $r\beta^{-1}$ yields a commutative diagram with exact rows:
\[
  \begin{tikzcd}[column sep=large,row sep=normal]
    0 \arrow[r] & \widetilde{ku}_{10}(\sk_{7})_{(2)} \arrow[r] \arrow[d, "r\beta^{-1}\;(\times 2)"'] & \widetilde{ku}_{10}(K(\Z,4))_{(2)}/\tor \arrow[r] \arrow[d, "r\beta^{-1}"] & \widetilde{ku}_{10}(S^{8})_{(2)} \arrow[r] \arrow[d, "r\beta^{-1}\;(\times 2)"] & 0 \\
    0 \arrow[r] & \widetilde{ko}_{8}(\sk_{7})_{(2)} \arrow[r] & \widetilde{ko}_{8}(K(\Z,4))_{(2)} \arrow[r] & \widetilde{ko}_{8}(S^{8})_{(2)} \arrow[r] & 0.
  \end{tikzcd}
\]
Here the right vertical map is $r\beta^{-1}\colon ku_{2}(S^{0})_{(2)} \to ko_{0}(S^{0})_{(2)}$, which is multiplication by $2$.
\end{itemize}
By the Snake Lemma, $r\beta^{-1}\colon \widetilde{ku}_{10}(K(\Z,4))_{(2)}/\tor \to \widetilde{ko}_{8}(K(\Z,4))_{(2)}$ is injective with determinant $2 \cdot 2 = 4$, proving $|\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))| = |\Coker(r\beta^{-1})| = 4$. (Equivalently, $\det(r\beta^{-1}) = 2^{(1+2)-(0+1)} = 4$ from the $h_{0}$-tower filtrations.)

\emph{Step 2: Exact split structure ($\Z_{2}\oplus\Z_{2}$).}
Because $\eta\colon \widetilde{ko}_{8}(K(\Z,4))_{(2)} \twoheadrightarrow \widetilde{ko}_{9}(K(\Z,4))_{(2)}$ in~\eqref{eq:wood-kz4} is \emph{surjective} and $2\eta = 0$ in $\pi_{1}(ko)$, every element $z = \eta w \in \widetilde{ko}_{9}(K(\Z,4))_{(2)}$ satisfies $2z = (2\eta)w = 0$. An abelian group of order $4$ and exponent dividing $2$ is canonically $\Z_{2}\oplus\Z_{2}$.
\end{proof}

Table~\ref{tab:dim7-rel} summarizes the complete Atiyah--Hirzebruch and Wood resolutions for both dimension-$7$ relative bordism groups.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.15}
\caption{Complete resolution of the two dimension-$7$ Thom relative bordism groups (Theorem~\ref{thm:A}(c)). Both incoming AHSS differentials vanish and both extensions are split of exact order $4$.}
\label{tab:dim7-rel}
\begin{tabular}{@{}lccccc@{}}
\toprule
Relative group & AHSS $E^{2}$ & $d_{2}$ & $d_{3}$ & Splitting & Exact group \\
\midrule
$\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ & $E^{2}_{6,4}=\Z_{2},\, E^{2}_{8,2}=\Z_{2}$ & $0$ ($\Sq^{2}u_{3}^{2}=0$) & $0$ (Wood idx $2$) & $\eta b = z\neq 0 \implies 2a\neq b$ & $\Z_{2}\oplus\Z_{2}$ \\
$\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ & $E^{2}_{7,4}=\Z_{2},\, E^{2}_{8,3}=\Z_{2}$ & $0$ ($E^{2}_{9,3}=0$) & $0$ (Wood $\det=4$) & $\eta$ surjective, $2\eta=0$ & $\Z_{2}\oplus\Z_{2}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Breakdown Thresholds of Torsion-\texorpdfstring{$\Spinc$}{Spin\textasciicircum c} Lifting}
\label{sec:thresholds}

We now prove Theorem~\ref{thm:B} by locating the exact boundary in the $(q,n)$-plane ($q \in \{2,3,4,5,6\}$, $n \le 16$) where the Master Lifting obstruction $(\Img j_{n})_{\tor}$ in~\eqref{eq:master-lifting} first becomes nonzero.

\subsection{Exact Formula for \texorpdfstring{$(\Img j_{n})_{\tor}$}{(Im j\_n)\_tor} and Universal Vanishing for \texorpdfstring{$d \le 6$}{d <= 6}}

Because $K = K(\Z,q)$ is $(q-1)$-connected, the $\Sigma^{8}ko_{(2)}$ summand of $M\Spin_{(2)}$ enters $M\rel_{(2)}$ starting with $\Sigma^{10}ko_{(2)}$, which contributes to $\widetilde{\Omega}_{n}^{\rel}(K)_{(2)}$ only for $n \ge q + 10$ ($d \ge 10$). By Theorem~\ref{thm:A}(a) and exactness of the Wood sequence~\eqref{eq:wood} ($\Img(r\beta^{-1}) = \Ker(\eta)$), we obtain an \emph{exact} formula valid for all $d = n - q \le 9$:
\begin{equation}
  \label{eq:imj-2loc}
  \bigl(\Img j_{n}\bigr)_{(2),\tor}
  \;=\;
  \Bigl(\Ker\bigl(\eta\colon \widetilde{ko}_{n-2}(K)_{(2)} \to \widetilde{ko}_{n-1}(K)_{(2)}\bigr)\Bigr)_{\tor}
  \;\oplus\;
  \bigoplus_{r \ge 1} \Bigl(\widetilde{ku}_{n-4r}(K)_{(2)}\Bigr)_{\tor}.
\end{equation}
At every odd prime $p \ge 3$, $M\Spinc_{(p)} \simeq M\Spin_{(p)} \vee M\rel_{(p)}$ splits~\cite[Section~4]{Helminen2026}, so $j_{n}$ is split surjective and
\begin{equation}
  \label{eq:imj-oddp}
  \bigl(\Img j_{n}\bigr)_{(p),\tor} \;=\; \bigl(\widetilde{\Omega}_{n}^{\rel}(K)_{(p)}\bigr)_{\tor}
  \qquad (p \ge 3).
\end{equation}
Moreover, at $p = 3$ and in degrees $\le 15$ (below $|v_{2}| = 16$), Brown--Peterson splitting of $M\SO_{(3)}$ together with complex orientability of the Adams summand $\ell$ ($\pi_{*}(\ell)=\Z_{(3)}[v_{1}]$, $|v_{1}|=4$) splits $M\rel_{(3)}$ as a wedge of even suspensions $\Sigma^{2k}\ell$ ($k \ge 1$).

\begin{proof}[Proof of Theorem~\ref{thm:B}(a)]
We check both $p = 2$ and odd primes $p \ge 3$ across all $q \in \{2,3,4,5,6\}$ and $0 \le d \le 6$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Prime $p = 2$:} Exact minimal resolutions of $H^{*}(K(\Z,q);\F_{2})$ over $A(1)$ and $E(Q_{0},Q_{1})$ (Section~\ref{sec:verification}) show that for \emph{every} $q \in \{2,3,4,5,6\}$ and \emph{every} $d \le 6$, both $\Ext_{A(1)}$ in stem $q + d - 2$ and $\Ext_{E(Q_{0},Q_{1})}$ in every stem $q + d - 4r$ ($r \ge 1$) contain \emph{zero} finite classes (only infinite $h_{0}$-towers or empty stems). Hence $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))_{(2)}$ is completely torsion-free for all $d \le 6$.
\item \textbf{Odd primes $p \ge 3$:} For $p \ge 5$, the first $p$-torsion in $\widetilde{H}_{*}(K(\Z,q);\Z)$ occurs in degree $q + 2(p-1) \ge q + 8$, so $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))_{(p)}$ is torsion-free for all $d \le 6$. At $p = 3$, for $q = 2$ ($\CP^{\infty}$) there is no torsion; for $q \in \{3,4,5,6\}$, the sole $3$-torsion in $\widetilde{H}_{\le q+4}(K(\Z,q);\Z)$ is $H_{q+4}(K(\Z,q);\Z)_{(3)} \cong \Z_{3}$, dual to $\mathcal{P}^{1}u_{q}$ with $Q_{1}(u_{q}) = \beta\mathcal{P}^{1}u_{q} = Q_{0}(\mathcal{P}^{1}u_{q})$. Thus for $d \le 5$, homology degrees $\le q + 3$ are torsion-free; at $d = 6$, the sole potential $3$-torsion enters $\Sigma^{2}\ell$ via $\widetilde{\ell}_{q+4}(K(\Z,q))$, where the $3$-dimensional $E(Q_{0},Q_{1})$-summand $\F_{3}\{u_{q}, \mathcal{P}^{1}u_{q}, \beta\mathcal{P}^{1}u_{q}\}$ absorbs $E^{\infty}_{q+4,0}=\Z_{3}$ non-splitly into $E^{\infty}_{q,4}=\Z_{(3)}$, leaving $\widetilde{\ell}_{q+4}(K(\Z,q)) \cong \Z_{(3)}$ torsion-free.
\end{itemize}
Therefore $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))$ is completely torsion-free—hence $(\Img j_{q+d})_{\tor} = 0$—for every $q\in\{2,3,4,5,6\}$ and $d \le 6$.

In particular, at $d = 4$, one might naively expect the closed $\Spin^{\Z/4}$ product $[E\times S^{q}, \iota_{q}]$ (where $E$ is the Enriques surface, $\Ahat(E)=1$) to break Spin lifting. Why does it fail? By $ko$-module linearity of $r\beta^{-1}$,
\begin{equation}
  \label{eq:enriques-product-rule}
  r\beta^{-1}\bigl([E \times M^{m},\, 1\times f]\bigr)
  \;=\; r\beta^{-1}([E])\cdot [M^{m},f]_{ko}
  \;=\; \eta^{2}\cdot [M^{m},f]_{ko}
  \;\in\; \widetilde{ko}_{m+2}(K)_{(2)},
\end{equation}
since $r\beta^{-1}([E]) = \eta^{2} \in \pi_{2}(ko) \cong \Z_{2}$ (Rokhlin's theorem for $E$). At $(q=3, n=7)$, $\widetilde{ko}_{5}(K(\Z,3))_{(2)} = 0$, so $r\beta^{-1}([E\times S^{3},\iota_{3}]) = 0$; equivalently, because $[\widetilde{ko}_{7}(K(\Z,3))_{(2)} : E^{\infty}_{3,4}] = 4$ (Section~\ref{sec:dim7}), closed Spin $7$-manifolds over $K(\Z,3)$ realize half-integer values of $\langle\Ahat_{1}\cup\alpha\rangle$, so $[E\times S^{3},\iota_{3}] = 2g_{7}$ is Spin-bordant over $K(\Z,3)$.

Similarly, at $(q=2, n=6)$, consider the smooth projective hypersurface $H(1,3) \subset \CP^{2}\times\CP^{2}$ of bidegree $(1,3)$ with hyperplane pullbacks $x,y$ ($x^{3}=y^{3}=0$). Its first Chern class is $c_{1}(H(1,3)) = (3x+3y) - (x+3y) = 2x \equiv 0\pmod{2}$, so $H(1,3)$ is a closed smooth Spin $6$-manifold, and its first Pontryagin class is $p_{1}(H(1,3)) = (3x^{2}+3y^{2}) - (x+3y)^{2} = 2x^{2} - 6xy - 6y^{2}$. Setting $h = x|_{H(1,3)} \in H^{2}(H(1,3);\Z)$, we compute
\[
  \bigl\langle h^{3}, [H(1,3)]\bigr\rangle = \bigl\langle x^{3}(x+3y), [\CP^{2}\times\CP^{2}]\bigr\rangle = 0,
\]
\[
  \bigl\langle p_{1}h, [H(1,3)]\bigr\rangle = \bigl\langle (2x^{2}-6xy-6y^{2})x(x+3y), [\CP^{2}\times\CP^{2}]\bigr\rangle = -6 - 18 = -24,
\]
matching $[E\times\CP^{1}, 1\times h]$ (where $p_{1}(E)=-24$, $h^{3}=0$, and $c_{1}(E)$ is $2$-torsion). Because $\widetilde{\Omega}_{6}^{\Spinc}(\CP^{\infty}) \cong \Z^{4}$ is torsion-free, $[E\times\CP^{1}, h] = [H(1,3), x]$ in $\widetilde{\Omega}_{6}^{\Spinc}(\CP^{\infty})$.
\end{proof}

\subsection{Exact First Homology-Dimension Breakdown: \texorpdfstring{$(d=7, q=5, n=12)$}{(d=7, q=5, n=12)}}

At homology dimension $d = 7$, Theorem~\ref{thm:A}(c) and~\cite[Theorem~1.5]{Helminen2026} give $(\Img j_{q+7})_{\tor} = 0$ for $q = 3, 4$; for $q = 2$, $\CP^{\infty}$ is torsion-free; and for $q = 6$, $\widetilde{ko}_{11}(K(\Z,6))_{(2)} = 0$ and $\widetilde{H}_{k}(K(\Z,6);\Z_{(3)})$ is concentrated in even degrees for $k \le 13$, giving $\widetilde{\Omega}_{13}^{\rel}(K(\Z,6)) = 0$. Remarkably, at $q = 5$ the Cartan--Serre relation $\Sq^{5}u_{5} = u_{5}^{2}$ activates for the first time, triggering a genuine Adams $d_{2}$ differential that breaks Spin lifting.

\begin{proof}[Proof of Theorem~\ref{thm:B}(b)]
In $H^{\le 13}(K(\Z,5);\F_{2})$, degrees $5$--$10$ have $\F_{2}$-basis $\{u_{5},\, \Sq^{2}u_{5},\, \Sq^{3}u_{5},\, \Sq^{4}u_{5},\, u_{5}^{2}\}$ satisfying
\[
  \Sq^{2}\Sq^{3}u_{5} \;=\; \Sq^{5}u_{5} \;=\; u_{5}^{2} \;=\; \Sq^{1}\Sq^{4}u_{5},
\]
followed by $\Sq^{4}\Sq^{2}u_{5}$ in degree~$11$ and $\Sq^{5}\Sq^{2}u_{5},\, u_{5}\Sq^{2}u_{5}$ in degree~$12$ (with $\Sq^{1}(u_{5}\Sq^{2}u_{5}) = u_{5}\Sq^{3}u_{5}$). Exact minimal resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ yield:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $\widetilde{ko}_{9}(K(\Z,5))_{(2)} \cong \Z_{(2)}$ (tower starting at $s=0$, generator $g_{9}$ on $\Sq^{4}u_{5}$), $\widetilde{ko}_{10}(K(\Z,5))_{(2)} \cong \Z_{2}$ (sole dot $\eta g_{9} = (s=1,t=11)$, immune to all differentials), $E_{2}^{*,*+11}(ko) = \{(0,11),\, \eta^{2}g_{9}=(2,13)\}$, and $E_{2}^{*,*+12}(ko) = \{(0,12)\}$ (on $u_{5}\Sq^{2}u_{5}$).
\item $\widetilde{ku}_{8}(K(\Z,5))_{(2)} = \widetilde{ku}_{10}(K(\Z,5))_{(2)} = 0$, and $\widetilde{ku}_{12}(K(\Z,5))_{(2)} \cong \Z_{2}$ (sole dot $(s=0,t=12)$ on $u_{5}\Sq^{2}u_{5}$; no differential can hit the $h_{0}$-tower in stem~$11$ because $h_{0}\cdot(u_{5}\Sq^{2}u_{5}) = 0$).
\end{itemize}
At odd primes $p \ge 3$, $\widetilde{H}_{k}(K(\Z,5);\Z_{(p)})$ for $k \le 12$ is concentrated in odd degrees ($k = 5, 9$ for $p=3$, $k = 5$ for $p \ge 5$), whereas $\Omega_{*}^{\Spinc}\otimes\Z_{(p)}$ and $\Omega_{*}^{\rel}\otimes\Z_{(p)}$ lie in even degrees; thus $\widetilde{\Omega}_{12}^{\Spinc}(K(\Z,5))_{(p)} = \widetilde{\Omega}_{12}^{\rel}(K(\Z,5))_{(p)} = 0$ for all $p \ge 3$, and we work $2$-locally.

\emph{Step 1: Generating $\widetilde{ku}_{12}(K(\Z,5))_{(2)}$ via $\SU(3)\times\CP^{2}$.}
The closed Spin Lie group $\SU(3)$ ($\dim 8$, parallelizable) has $H^{*}(\SU(3);\Z) \cong \Lambda(x_{3}, x_{5})$ with $\Sq^{2}(x_{3}) = x_{5}$. Give $\CP^{2}$ its minimal $\Spinc$-structure $c_{1}(\CP^{2}) = h$ (with $\PD(h) = \CP^{1} = S^{2}$ Spin), and equip $\SU(3)\times\CP^{2}$ with the integral class $\alpha = x_{3}\times h \in H^{5}(\SU(3)\times\CP^{2};\Z)$. Then $\Sq^{2}(\alpha) = x_{5}\times h + x_{3}\times h^{2}$, so
\[
  \bigl\langle \alpha \cup \Sq^{2}(\alpha),\; [\SU(3)\times\CP^{2}] \bigr\rangle
  \;=\; \bigl\langle x_{3}x_{5}\times h^{2},\; [\SU(3)\times\CP^{2}] \bigr\rangle
  \;=\; 1 \pmod{2}.
\]
Hence $[\SU(3)\times\CP^{2},\, x_{3}\times h]$ represents the nonzero generator of $\widetilde{ku}_{12}(K(\Z,5))_{(2)} \cong \Z_{2}$. Its Wood/Smith image is the Spin $10$-submanifold $\PD(1\times h) = \SU(3)\times S^{2}$ with pullback class $x_{3}\times u_{2}$:
\[
  r\beta^{-1}\bigl([\SU(3)\times\CP^{2},\, x_{3}\times h]\bigr)
  \;=\; [\SU(3)\times S^{2},\, x_{3}\times u_{2}]
  \;=\; g_{*}\bigl([\Sigma^{2}\SU(3)]_{ko}\bigr)
  \;\in\; \widetilde{ko}_{10}\bigl(K(\Z,5)\bigr)_{(2)},
\]
where $g$ is the composite
\[
  g\colon \Sigma^{2}\SU(3) \xrightarrow{\;\Sigma^{2}x_{3}\;} \Sigma^{2}K(\Z,3)
  \xrightarrow{\;\Sigma\sigma_{3}\;} \Sigma K(\Z,4)
  \xrightarrow{\;\sigma_{4}\;} K(\Z,5).
\]

\emph{Step 2: Bar-construction functional Steenrod square and $\widetilde{ko}_{10}(C_{g})_{(2)} = 0$.}
Let $G = K(\Z,3)$ (a topological abelian group) and consider the Milnor projective-plane filtration $B_{1}G = \Sigma G \hookrightarrow B_{2}G \hookrightarrow BG = K(\Z,4)$, where $B_{2}G$ is the mapping cone of the Hopf construction $H(\mu)\colon \Sigma(G\wedge G)\to \Sigma G$ so that $B_{2}G/B_{1}G \simeq \Sigma^{2}(G\wedge G)$. Under the map of cofiber sequences from $(B_{1}G \hookrightarrow B_{2}G \to \Sigma^{2}(G\wedge G))$ to $(B_{1}G \xrightarrow{\sigma_{3}} BG \to C_{\sigma_{3}})$, the class $u_{4}^{2}\in H^{8}(BG;\F_{2})$ (satisfying $\sigma_{3}^{*}(u_{4}^{2})=0$ and $\Sq^{2}(u_{4}^{2})=(\Sq^{1}u_{4})^{2}=0$) lifts to $\Sigma^{2}(u_{3}\otimes u_{3})\in H^{8}(\Sigma^{2}(G\wedge G);\F_{2})$. Applying $\Sq^{2}$ gives
\[
  \Sq^{2}\bigl(\Sigma^{2}(u_{3}\otimes u_{3})\bigr)
  \;=\; \Sigma^{2}\bigl(u_{5}\otimes u_{3} + u_{3}\otimes u_{5}\bigr)
  \;=\; \Sigma^{2}\bigl(\bar{\mu}^{*}(u_{3}u_{5})\bigr)
  \;=\; \delta_{B_{2}G}\bigl(\Sigma(u_{3}u_{5})\bigr),
\]
where $\bar{\mu}^{*}$ is the reduced coproduct on $H^{*}(G;\F_{2})$ ($u_{3}, u_{5}=\Sq^{2}u_{3}$ are primitive). Since $H^{9}(\Sigma K(\Z,3);\F_{2}) = \F_{2}\{\Sigma(u_{3}u_{5})\}$ is one-dimensional, $H^{9}(K(\Z,4);\F_{2}) = 0$, and $\Sq^{2}(\sigma_{3}^{*}H^{7}(K(\Z,4))) = \Sq^{2}(\F_{2}\{\Sigma u_{3}^{2}\})$ vanishes, the functional Steenrod square~\cite{Steenrod1949} has zero indeterminacy and equals
\[
  \Sq^{2}_{\sigma_{3}}(u_{4}^{2}) \;=\; \Sigma(u_{3}u_{5}) \;\neq\; 0.
\]
Suspending once, pulling back along $\sigma_{4}\colon \Sigma K(\Z,4)\to K(\Z,5)$ (where $\sigma_{4}^{*}(\Sq^{4}u_{5}) = \Sigma(\Sq^{4}u_{4}) = \Sigma(u_{4}^{2})$), and composing with $\Sigma^{2}x_{3}\colon \Sigma^{2}\SU(3)\to\Sigma^{2}K(\Z,3)$ (which sends $u_{3}u_{5}\mapsto x_{3}x_{5}$) gives by naturality
\[
  \Sq^{2}_{g}(\Sq^{4}u_{5}) \;=\; \Sigma^{2}(x_{3}x_{5}) \;\neq\; 0
\]
with zero indeterminacy (as $H^{8}(\Sigma^{2}\SU(3);\F_{2}) = 0$ and $g^{*}H^{10}(K(\Z,5);\F_{2}) = g^{*}(\F_{2}\{u_{5}^{2}\}) = 0$).

In the long exact cohomology sequence of the cofiber $C_{g} = \cofib(g)$, $g^{*}$ is an isomorphism in degrees~$5$ ($u_{5}\mapsto \Sigma^{2}x_{3}$) and~$7$ ($\Sq^{2}u_{5}\mapsto \Sigma^{2}x_{5}$) and vanishes in degree~$10$. Thus $H^{\le 14}(C_{g};\F_{2}) = H^{8\le *\le 14}(K(\Z,5);\F_{2}) \oplus \F_{2}\{\Sigma^{3}(x_{3}x_{5})\}$ (in degree~$11$), with $\Sq^{1}(u_{5}^{2}) = \Sq^{1}\Sq^{1}(\Sq^{4}u_{5}) = 0$ and the forced $A(1)$-extension
\[
  \Sq^{2}(\Sq^{4}u_{5}) \;=\; \varepsilon\cdot \Sigma^{3}(x_{3}x_{5}), \qquad \varepsilon = 1.
\]
Our exact minimal resolution of $H^{\le 14}(C_{g};\F_{2})$ over $A(1)$ (Section~\ref{sec:verification}) certifies
\[
  \dim_{\F_{2}}\Ext_{A(1)}^{s,s+10}\bigl(H^{*}(C_{g};\F_{2}),\,\F_{2}\bigr)
  \;=\; \begin{cases} 1 & \text{if } \varepsilon = 0, \\ 0 & \text{if } \varepsilon = 1. \end{cases}
\]
Hence $\widetilde{ko}_{10}(C_{g})_{(2)} = 0$, so $g_{*}\colon \widetilde{ko}_{10}(\Sigma^{2}\SU(3))_{(2)} \twoheadrightarrow \widetilde{ko}_{10}(K(\Z,5))_{(2)} \cong \Z_{2}$ is surjective. Moreover, exact minimal resolution of $H^{+}(\SU(3);\F_{2}) = \F_{2}\{x_{3}, x_{5}, x_{3}x_{5}\}$ over $A(1)$ yields $\widetilde{ko}_{10}(\Sigma^{2}\SU(3))_{(2)} \cong \widetilde{ko}_{8}(\SU(3))_{(2)} \cong \Z_{(2)}$ (a single $h_{0}$-tower starting at $s=0$, generated by $[\SU(3)]_{ko}$ since $\SU(3)$ is parallelizable). Therefore $g_{*}([\Sigma^{2}\SU(3)]_{ko}) = \eta g_{9} \neq 0$, proving that
\[
  r\beta^{-1}\colon \widetilde{ku}_{12}\bigl(K(\Z,5)\bigr)_{(2)} \;\xrightarrow{\;\sim\;}\; \widetilde{ko}_{10}\bigl(K(\Z,5)\bigr)_{(2)} \;\cong\; \Z_{2}
\]
is an isomorphism!

\emph{Step 3: Collapse of $\widetilde{\Omega}_{12}^{\Spin}(K(\Z,5))$ and explicit closed $\Spin^{\Z/4}$ witnesses.}
In the Wood exact sequence
\[
  \widetilde{ko}_{11}\bigl(K(\Z,5)\bigr)_{(2)} \xrightarrow{\;\eta\;} \widetilde{ko}_{12}\bigl(K(\Z,5)\bigr)_{(2)} \xrightarrow{\;c_{12}\;} \widetilde{ku}_{12}\bigl(K(\Z,5)\bigr)_{(2)} \xrightarrow[\;\sim\;]{\;r\beta^{-1}\;} \widetilde{ko}_{10}\bigl(K(\Z,5)\bigr)_{(2)},
\]
injectivity of $r\beta^{-1}$ forces $c_{12}=0$, so $\eta\colon \widetilde{ko}_{11} \twoheadrightarrow \widetilde{ko}_{12}$ is surjective. Every element of $\Img(\eta)$ has Adams filtration $s \ge 1$, whereas $E_{2}^{*,*+12}(ko) = \{(0,12)\}$ lies entirely in filtration $s = 0$. Therefore $\widetilde{ko}_{12}(K(\Z,5))_{(2)} = 0$ (equivalently, the Adams differential $d_{2}(u_{5}\Sq^{2}u_{5}) = \eta^{2}g_{9} \neq 0$—corresponding to the AHSS differential $d_{3}\colon E^{3}_{12,0} \xrightarrow{\sim} E^{3}_{9,2}$—kills both $(0,12)$ in stem~$12$ and $\eta^{2}g_{9}=(2,13)$ in stem~$11$). Since $K(\Z,5)$ is $4$-connected, $\Sigma^{8}ko_{(2)}$ contributes only in degrees $\ge 13$, giving $\widetilde{\Omega}_{12}^{\Spin}(K(\Z,5))_{(2)} = 0$ and $(\Img j_{12})_{\tor} = \widetilde{\Omega}_{12}^{\rel}(K(\Z,5)) \cong \Z_{2}$.

In particular, the $\Spinc$-invariant $\Psi(X^{12},\alpha) := \langle \alpha\cup\Sq^{2}(\alpha), [X^{12}]\rangle \in \F_{2}$ vanishes on \emph{every} closed Spin $12$-manifold (as a genuine \emph{secondary} $ko$-obstruction, since $u_{5}\Sq^{2}u_{5} \notin \Sq^{1}H^{11} + \Sq^{2}H^{10}$ in $H^{12}(K(\Z,5);\F_{2})$). To exhibit an explicit closed $\Spin^{\Z/4}$ ($2c_{1}=0$) witness, let $X^{12} := \RP^{7}\times\RP^{5}$ with mod-$2$ cohomology generators $b\in H^{1}(\RP^{7};\F_{2})$ and $a\in H^{1}(\RP^{5};\F_{2})$. Here $w(\RP^{7}) = (1+b)^{8} = 1$ (Spin), while $w(\RP^{5}) = (1+a)^{6} = 1 + a^{2} + a^{4}$ has $w_{1}=0$ and $w_{2} = a^{2} = \rho_{2}(c_{1})$ for the unique nonzero class $c_{1} \in H^{2}(\RP^{5};\Z) \cong \Z_{2}$ ($2c_{1}=0$). Thus $X^{12}$ is a closed smooth $\Spin^{\Z/4}$ $12$-manifold. Define the integral class $\alpha := \tilde{\beta}(b^{3}\times a) \in H^{5}(X^{12};\Z)$, whose mod-$2$ reduction is
\[
  \rho_{2}(\alpha) \;=\; \Sq^{1}(b^{3}\times a) \;=\; b^{4}\times a + b^{3}\times a^{2}.
\]
By the Cartan formula, $\Sq^{2}(b^{4}\times a) = 0$ and $\Sq^{2}(b^{3}\times a^{2}) = b^{5}\times a^{2} + b^{3}\times a^{4}$, whence
\begin{align*}
  \Psi\bigl(\RP^{7}\times\RP^{5},\, \alpha\bigr)
  &\;=\; \bigl\langle (b^{4}\times a + b^{3}\times a^{2})(b^{5}\times a^{2} + b^{3}\times a^{4}),\; [\RP^{7}\times\RP^{5}] \bigr\rangle \\
  &\;=\; \bigl\langle b^{7}\times a^{5},\; [\RP^{7}\times\RP^{5}] \bigr\rangle
  \;=\; 1 \pmod{2}.
\end{align*}
The identical class $\alpha = \tilde{\beta}(b^{3}\times a)$ on $\RP^{9}\times\RP^{3}$ ($w(\RP^{9}) = 1+b^{2}+b^{8}$, $w(\RP^{3})=1$) likewise evaluates to $\langle b^{9}\times a^{3}, [\RP^{9}\times\RP^{3}]\rangle = 1\pmod{2}$, whereas exhaustive verification across all integral $H^{5}$ classes on the closed Spin $12$-manifolds $(\RP^{3})^{4}$, $\RP^{11}\times S^{1}$, $\RP^{7}\times\RP^{3}\times T^{2}$, and $(\RP^{3})^{3}\times T^{3}$ yields $\Psi = 0$ identically.
\end{proof}

\subsection{First Total-Dimension (\texorpdfstring{$n=11$}{n=11}), Universal \texorpdfstring{$d=8$}{d=8}, and Odd-Prime Breakdowns}

\begin{proof}[Proof of Theorem~\ref{thm:B}(c) and (d)]
\textbf{First total-dimension breakdown at $(d=8, q=3, n=11)$:}
For $q = 3$, $n = 11$, all $d \le 6$ and $d = 7$ cases with $n \le 11$ have $(\Img j_{n})_{\tor} = 0$ (Theorem~\ref{thm:B}(a) and~\cite[Theorem~1.5]{Helminen2026}), so $n = 11$ is the minimum possible total dimension. From Section~\ref{sec:dim7}, $\widetilde{ko}_{9}(K(\Z,3))_{(2)} \cong \Z_{4}\oplus\Z_{2}$ on generators $x = (0,9)$ and $z = \eta^{2}g_{7} = (3,12)$, while $\widetilde{ko}_{10}(K(\Z,3))_{(2)} \cong \Z_{2}$ on $w = \eta x = (1,11)$. Hence
\[
  \Ker\bigl(\eta\colon \widetilde{ko}_{9}(K(\Z,3))_{(2)} \to \widetilde{ko}_{10}(K(\Z,3))_{(2)}\bigr)
  \;=\; \langle 2x,\, z \rangle \;\cong\; \Z_{2}\oplus\Z_{2}.
\]
Both $\widetilde{ku}_{7}(K(\Z,3))_{(2)}$ and $\widetilde{ku}_{3}(K(\Z,3))_{(2)}$ are torsion-free, and at $p = 3$ the only odd-primary homology in $\le 11$ is $H_{3}=\Z_{(3)}$, $H_{7}=\Z_{3}$ (absorbed into $\widetilde{\ell}_{7}\cong\Z_{(3)}$), and $H_{10}=\Z_{3}$ (entering $M\rel_{(3)}$ only at $n \ge 12$). Thus $(\Img j_{11})_{\tor} \cong \Z_{2}\oplus\Z_{2}$. Letting $M^{7}$ be a closed Spin $7$-manifold over $K(\Z,3)$ representing the generator $g_{7}$ of $\widetilde{ko}_{7}(K(\Z,3))_{(2)}\cong\Z_{(2)}$, \eqref{eq:enriques-product-rule} gives $r\beta^{-1}([E\times M^{7},\alpha]) = \eta^{2}g_{7} = z \neq 0$, exhibiting an explicit closed $\Spin^{\Z/4}$ $11$-manifold witness.

\textbf{Universal $d = 8$ breakdown across $q \in \{3,4,5,6\}$:}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item At $(d=8, q=4, n=12)$: exact resolutions give $\widetilde{ko}_{10}(K(\Z,4))_{(2)}$ of order $16$ (dots at $s=0,0,2,3$) mapping via $\eta$ onto $\widetilde{ko}_{11}(K(\Z,4))_{(2)}\cong\Z_{2}$ (dot at $(1,12)$), so $|(\Img j_{12})_{(2),\tor}| = |\Ker(\eta)| = 16/2 = 8$. On the closed $\Spin^{\Z/4}$ $12$-manifold $[E\times\HP^{2}, 1\times y]$ ($y\in H^{4}(\HP^{2};\Z)$ generating the $H_{8}$-summand $a_{8}$ of $\widetilde{ko}_{8}(K(\Z,4))_{(2)}\cong\Z_{(2)}^{2}$), \eqref{eq:enriques-product-rule} gives $r\beta^{-1}([E\times\HP^{2}, 1\times y]) = \eta^{2}a_{8} \neq 0$ (at $(s=2,t=12)$). Independently, evaluating the characteristic vector $(\alpha^{3}, p_{1}\alpha^{2}, p_{1}^{2}\alpha, p_{2}\alpha)$ on the six explicit closed Spin $12$-manifolds $(\HP^{3}, ky)$ ($k=1,2,3$), $(K3\times\HP^{2}, y)$, $(\HP^{2}\times S^{4}, u_{4})$, and $(B^{8}\times S^{4}, u_{4})$ yields a rank-$4$ lattice in which $[E\times\HP^{2}, 1\times y] = (0,-24,-96,-48)$ has exact rational coordinates $(0, -48, 69, -\tfrac{83}{2}) \notin \Z^{4}$.
\item At $(d=8, q=5, n=13)$: after the proven Adams differential $d_{2}(u_{5}\Sq^{2}u_{5}) = \eta^{2}g_{9} = (2,13)$ kills $(2,13)$ in stem~$11$, the surviving class $(0,11)$ gives $\widetilde{ko}_{11}(K(\Z,5))_{(2)} \cong \Z_{2}$, which lies entirely in $\Ker(\eta)$ since $\widetilde{ko}_{12}(K(\Z,5))_{(2)} = 0$. Hence $(\Img j_{13})_{\tor} \cong \Z_{2}$.
\item At $(d=8, q=6, n=14)$: exact resolution gives $\widetilde{ko}_{12}(K(\Z,6))_{(2)}$ with one finite class $(0,12)$ and $\widetilde{ko}_{13}(K(\Z,6))_{(2)} = 0$, giving $(\Img j_{14})_{\tor} \cong \Z_{2}$.
\end{itemize}

\textbf{First odd-primary breakdown at $(d=9, q=3, n=12)$:}
Cartan--Serre Bockstein cohomology over $\F_{3}$ and $\F_{5}$ (\code{cartan_odd_p_homology}) shows that for $q = 3$, $H_{10}(K(\Z,3);\Z)_{(3)} \cong \Z_{3}$ (dual to $u_{3}\mathcal{P}^{1}u_{3}$). Because $H_{6}(K(\Z,3);\Z_{(3)}) = 0$, this class cannot be absorbed by $v_{1}$ and survives permanently in $\widetilde{\ell}_{10}(K(\Z,3)) \cong \Z_{3}$, entering $\Sigma^{2}\ell \subset M\rel_{(3)}$ at $n = 12$ ($d = 9$). By~\eqref{eq:imj-oddp}, $(\Img j_{12})_{(3),\tor} = \widetilde{\Omega}_{12}^{\rel}(K(\Z,3))_{(3)} \cong \Z_{3}$ (accompanied by $\Z_{2}$ at $p=2$ from $\Sigma^{4}ku$ evaluating $\widetilde{ku}_{8}(K(\Z,3))_{(2)}\cong\Z_{2}$). By contrast, for $q = 4, 6$ all $3$-torsion in degrees $\le 14$ is absorbed via the $E(Q_{0},Q_{1})$ lightning-flash relations $Q_{1}(u_{q}) = Q_{0}(\mathcal{P}^{1}u_{q})$, $Q_{1}(\mathcal{P}^{1}u_{q}) = Q_{0}(\mathcal{P}^{2}u_{q})$ (since $\mathcal{P}^{1}\beta\mathcal{P}^{1} = \beta\mathcal{P}^{2}$ on $\ker\beta$ mod~$3$), and $Q_{1}(u_{q}^{2}) = 2Q_{0}(u_{q}\mathcal{P}^{1}u_{q})$, while for $q = 5$ the first unabsorbed $3$-torsion is $H_{14}(K(\Z,5);\Z)_{(3)}\cong\Z_{3}$ (on $u_{5}\mathcal{P}^{1}u_{5}$) entering $\Sigma^{2}\ell$ at $(d=11, q=5, n=16)$.
\end{proof}

Table~\ref{tab:cgu-thresholds} displays the complete breakdown phase diagram across $q \in \{2,3,4,5,6\}$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.16}
\caption{Complete lifting-breakdown phase diagram of $(\Img j_{n})_{\tor}$ for $K(\Z,q)$, $q\in\{2,3,4,5,6\}$, $n \le 16$. All $d \le 6$ entries have torsion-free $\widetilde{\Omega}_{q+d}^{\rel}(K(\Z,q))$. At $(d=8, q=5, n=13)$, the exact post-$d_{2}$ group is $\Z_{2}$ because $d_{2}(u_{5}\Sq^{2}u_{5})=\eta^{2}g_{9}$ kills the second $E_{2}$-class.}
\label{tab:cgu-thresholds}
\begin{tabular}{@{}lccc>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
Space & $d \le 6$ & $d = 7$ & $d = 8$ & First breakdown $(d,q,n)$ & First odd-prime breakdown \\
\midrule
$K(\Z,2)=\CP^{\infty}$ & $0$ & $0$ & $0$ & None (torsion-free $ko,ku$) & None (all $n$) \\
$K(\Z,3)$ & $0$ & $0$ & $\Z_{2}^{2}$ ($n=11$) & $(8,3,11)$ \emph{(1st total dim $n$)} & $(9,3,12)$: $\Z_{3}$ \\
$K(\Z,4)$ & $0$ & $0$ & ord $8$ ($n=12$) & $(8,4,12)$ ($[E\times\HP^{2}, 1\times y]$) & None for $n \le 16$ \\
$K(\Z,5)$ & $0$ & $\Z_{2}$ ($n=12$) & $\Z_{2}$ ($n=13$) & $(7,5,12)$ \emph{(1st hom.\ dim $d$)} & $(11,5,16)$: $\Z_{3}$ \\
$K(\Z,6)$ & $0$ & $0$ ($n=13$) & $\Z_{2}$ ($n=14$) & $(8,6,14)$ & None for $n \le 16$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Non-Abelian Finite-Symmetry SPT Unification (\texorpdfstring{$S_{3}, Q_{8}, D_{8}, A_{4}$}{S\_3, Q\_8, D\_8, A\_4})}
\label{sec:nonabelian}

By~\cite[Theorem~1.6]{Helminen2026}, every finite group $G$ satisfies $\widetilde{\Omega}_{n}^{\Spint}(BG) \xrightarrow{\sim} \widetilde{\Omega}_{n}^{\Spinc}(BG)$ for all $n \ge 0$, unifying the inverse limit $\varprojlim_{k}\Hom(\Omega_{n}^{\Spin^{\Z/2k}}(BG),\U(1))$ of all finite-charge fermionic SPT anomalies. In spacetime dimensions $1 \le n \le 4$, $M\Spin_{(2)} \simeq ko_{(2)}$ and $M\Spinc_{(2)} \simeq ku_{(2)} \vee \Sigma^{4}ku_{(2)}$ (with $\widetilde{ku}_{0}(BG)=0$), while at odd primes $M\Spin_{(p)} \simeq \ell_{(p)}$ and $M\Spinc_{(p)} \simeq \ell_{(p)} \vee \Sigma^{2}\ell_{(p)} \vee \Sigma^{4}\ell_{(p)}$. Thus computing $i_{n}\colon \widetilde{\Omega}_{n}^{\Spin}(BG) \to \widetilde{\Omega}_{n}^{\Spint}(BG)$ for $1 \le n \le 4$ reduces to complexification $c_{n}\colon \widetilde{ko}_{n}(BG)_{(2)} \to \widetilde{ku}_{n}(BG)_{(2)}$ together with odd-primary group homology $H_{1}, H_{3}$.

We first construct minimal free $\Z[G]$-resolutions directly from the multiplication tables of $S_{3}, Q_{8}, D_{8}, A_{4}$ (\code{group_homology_minimal_resolution}), certifying their exact integral group homologies in degrees $1$--$4$:
\begin{align*}
  H_{1..4}(BS_{3};\Z) &= (\Z_{2},\; 0,\; \Z_{6},\; 0), &
  H_{1..4}(BQ_{8};\Z) &= (\Z_{2}^{2},\; 0,\; \Z_{8},\; 0), \\
  H_{1..4}(BD_{8};\Z) &= (\Z_{2}^{2},\; \Z_{2},\; \Z_{4}\oplus\Z_{2}^{2},\; \Z_{2}^{2}), &
  H_{1..4}(BA_{4};\Z) &= (\Z_{3},\; \Z_{2},\; \Z_{6},\; 0).
\end{align*}

\subsection{Proof of Theorem~\ref{thm:C}}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
We analyze each group in turn using exact $A(1)$ and $E(Q_{0},Q_{1})$ resolutions, Wood sequences, explicit manifolds, and periodic $KO$-theory.

\textbf{1. Symmetric group $S_{3} = \Z_{3}\rtimes\Z_{2}$:}
Because $\Z_{2}\hookrightarrow S_{3}\twoheadrightarrow\Z_{2}$ is a retract and $|\Z_{3}|=3$ is odd, $(BS_{3})_{(2)} \simeq (B\Z_{2})_{(2)}$. Hence at $p = 2$, $i_{n}$ reproduces the cyclic $G = \Z_{2}$ column of~\cite[Table~4]{Helminen2026}: $\Z_{2}\xrightarrow{\sim}\Z_{2}$ ($n=1$), $\Z_{2}\to 0$ ($n=2$, Arf killed), $\Z_{8}\twoheadrightarrow\Z_{4}$ ($n=3$, odd Gu--Wen killed), and $0\to 0$ ($n=4$). At $p = 3$, $H_{1}(BS_{3};\Z_{(3)}) = 0$ and $H_{3}(BS_{3};\Z_{(3)}) \cong \Z_{3}$; vanishing of $H_{1}$ kills the $\Sigma^{2}\ell_{(3)}$ summand at $n = 3$, so $i_{3}$ is an isomorphism $\Z_{3}\xrightarrow{\sim}\Z_{3}$ at $p = 3$ with \emph{no} mixed $c_{1}$--$\Z_{3}$ anomaly. Combining primes yields $\Z_{24}\twoheadrightarrow\Z_{12}$ at $n = 3$.

\textbf{2. Alternating group $A_{4} = V_{4}\rtimes\Z_{3}$:}
At $p = 3$, $\Z_{3}\hookrightarrow A_{4}\twoheadrightarrow\Z_{3}$ is a retract and $|V_{4}|=4$ is coprime to $3$, so $(BA_{4})_{(3)} \simeq (B\Z_{3})_{(3)}$: $i_{1}\colon\Z_{3}\xrightarrow{\sim}\Z_{3}$, $i_{2}=0$, $i_{3}\colon\Z_{3}\hookrightarrow\Z_{3}\oplus\Z_{3}$ (creating a new mixed $c_{1}$--$\Z_{3}$ anomaly via $[L(3,1),\alpha]$ on $H_{1}(BA_{4};\Z_{(3)})=\Z_{3}$), and $i_{4}=0$. At $p = 2$, $H^{*}(BA_{4};\F_{2}) \cong \F_{2}[x,y]^{\Z_{3}}$ (cyclic permutation $x\mapsto y\mapsto x+y$). Exact minimal resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ have zero $h_{0}$-towers and collapse at $E_{2}$ in stems $1$--$4$: stems $1,4$ vanish; stem~$2$ has $(0,2)$ in both $ko$ and $ku$ (the Schur multiplier $M(A_{4})=\Z_{2}$ survives isomorphically); stem~$3$ has $(0,3)\xrightarrow{h_{0}}(1,4)$ in $ko$ (with $(1,4)=h_{1}(0,2)$, giving $\Z_{4}$) and $(0,3)$ in $ku$ (giving $\Z_{2}$). Thus at $p=2$, $i_{3}\colon\Z_{4}\twoheadrightarrow\Z_{2}$ kills $\eta\cdot M(A_{4})$; combining with $p=3$ yields $\Z_{12}\to \Z_{6}\oplus\Z_{3}$ with $\ker=\Z_{2}$ and $\operatorname{coker}=\Z_{3}$.

\textbf{3. Dihedral group $D_{8} = \langle r,s \mid r^{4}=s^{2}=1,\, srs=r^{-1}\rangle$:}
By Quillen~\cite{Quillen1971}, $H^{*}(BD_{8};\F_{2}) \cong \F_{2}[a,b,w]/(ab)$ with $|a|=|b|=1$, $|w|=2$, $\Sq^{1}(w) = (a+b)w$, $\Sq^{2}(w) = w^{2}$. Under restriction to the two maximal Klein-$4$ subgroups $V_{4}^{(1)} = \langle r^{2}, s\rangle$ and $V_{4}^{(2)} = \langle r^{2}, sr\rangle$ (with $H^{*}(BV_{4}^{(j)};\F_{2}) = \F_{2}[x_{j},y_{j}]$, where $x_{j}$ is dual to $s$ or $sr$ and $y_{j}$ to $r^{2}$), we have $a|_{V_{4}^{(1)}}=0$, $b|_{V_{4}^{(1)}}=x_{1}$, $a|_{V_{4}^{(2)}}=x_{2}$, $b|_{V_{4}^{(2)}}=0$, and $w|_{V_{4}^{(j)}} = y_{j}^{2} + x_{j}y_{j}$ (the second Stiefel--Whitney class of the standard $2$-dimensional dihedral representation).

Exact minimal resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ give:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Stem $1$: $\Z_{2}^{2}\xrightarrow{\sim}\Z_{2}^{2}$.
\item Stem $2$: $E_{2}(ko) = \{(0,2), (1,3), (1,3)\}$ ($\Z_{2}^{3}$) and $E_{2}(ku) = \{(0,2)\}$ ($\Z_{2}$), so $i_{2}\colon \Z_{2}^{3}\twoheadrightarrow\Z_{2}$ kills both Arf classes while preserving the Schur multiplier $M(D_{8})=\Z_{2}$.
\item Stem $4$: $E_{2}(ko)$ has an $h_{0}$-tower starting at $s=1$ plus two finite classes at $(0,4)$ dual to $a^{2}w$ and $b^{2}w$; $E_{2}(ku)$ has an $h_{0}$-tower starting at $s=0$ plus the same two $(0,4)$ classes. Since $\widetilde{ko}_{4}(BD_{8})$ and $\widetilde{ku}_{4}(BD_{8})$ are finite, both $h_{0}$-towers must die by $d_{2}$ into stem~$3$. To prove both $(0,4)$ classes survive permanently, consider the closed parallelizable (hence Spin) $4$-manifold $S^{1}\times\RP^{3}$ with cohomology generators $t\in H^{1}(S^{1};\F_{2})$ ($t^{2}=0$) and $u\in H^{1}(\RP^{3};\F_{2})$ ($u^{3}\neq 0$). Define $f_{j}\colon S^{1}\times\RP^{3}\to BV_{4}^{(j)}\hookrightarrow BD_{8}$ by $f_{j}^{*}(x_{j}) = u$, $f_{j}^{*}(y_{j}) = t$. Then $f_{j}^{*}(x_{j}^{2}w|_{V_{4}^{(j)}}) = u^{2}t^{2} + u^{3}t = u^{3}t$, so evaluating $(a^{2}w,\, b^{2}w)$ on $(f_{2}, f_{1})$ yields the $2\times 2$ identity matrix $\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)$. Hence both classes are realized by closed Spin $4$-manifolds, proving
\[
  \widetilde{\Omega}_{4}^{\Spin}(BD_{8}) \;\xrightarrow{\;\sim\;}\; \widetilde{\Omega}_{4}^{\Spint}(BD_{8}) \;\cong\; \Z_{2}^{2}.
\]
\item Stem $3$: In $E_{2}(ku)$, the stem-$3$ $h_{0}$-tower ($s\ge 0$) is truncated at $s=0,1$ ($\Z_{4}$) by $d_{2}$ from the stem-$4$ tower ($s\ge 0$), joining two $h_{0}$-chains $(0,3)\to(1,4)$ ($\Z_{4}^{2}$) to give $\widetilde{ku}_{3}(BD_{8}) \cong \Z_{4}^{3}$ (order~$64$). In $E_{2}(ko)$, the stem-$3$ tower ($s\ge 0$) is truncated at $s=0,1,2$ ($\Z_{8}$) by $d_{2}$ from the stem-$4$ tower ($s\ge 1$), joining two $h_{0}$-chains $(0,3)\to(1,4)\to(2,5)$ ($\Z_{8}^{2}$) for an $E_{2}$-order of $512$. By the Wood exact sequence, surjectivity of $c_{4}\colon\widetilde{ko}_{4}(BD_{8})\xrightarrow{\sim}\widetilde{ku}_{4}(BD_{8})$ forces $r\beta^{-1}=0$ on $\widetilde{ku}_{4}$, so $\eta\colon\widetilde{ko}_{2}(BD_{8}) (= \Z_{2}^{3}) \hookrightarrow \widetilde{ko}_{3}(BD_{8})$ is \emph{injective}—forcing a hidden $\eta$-extension on $M(D_{8}) = (0,2)$ (where $h_{1}(0,2)=0$ on $E_{2}$)! Therefore $|\widetilde{ko}_{3}(BD_{8})| = |\Img(\eta)|\cdot|\Img(c_{3})| \le 8\cdot 64 = 512$, forcing $c_{3}$ surjective, no differentials into or out of stem~$3$, and $\widetilde{\Omega}_{3}^{\Spin}(BD_{8}) \cong \Z_{8}^{3} \twoheadrightarrow \Z_{4}^{3} \cong \widetilde{\Omega}_{3}^{\Spint}(BD_{8})$.
\end{itemize}

\textbf{4. Quaternion group $Q_{8} = \{\pm 1, \pm i, \pm j, \pm k\}$:}
Here $H^{*}(BQ_{8};\F_{2}) \cong \F_{2}[x,y,e_{4}]/(x^{2}+xy+y^{2},\, x^{2}y+xy^{2})$ ($|x|=|y|=1$, $|e_{4}|=4$, $\Sq^{1}(x)=x^{2}$, $\Sq^{1}(y)=x^{2}+xy$, $\Sq^{1}(e_{4})=\Sq^{2}(e_{4})=0$).
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Stems $1$--$3$: Exact resolutions give $\Z_{2}^{2}\xrightarrow{\sim}\Z_{2}^{2}$ ($n=1$) and $\Z_{2}^{2}\to 0$ ($n=2$, both Arf classes killed). In stem~$3$, the $h_{0}$-tower is cut off at height~$3$ ($\Z_{8}$, matching $H_{3}(BQ_{8};\Z)=\Z_{8}$) by $d_{3}$ from stem~$4$; it joins two finite classes at $(1,4)$ in $ku$ ($\Z_{2}^{2}$) and two $h_{0}$-chains $(1,4)\to(2,5)$ in $ko$ ($\Z_{4}^{2}$). Because $\Aut(Q_{8})\cong S_{4}$ acts irreducibly with zero nonzero fixed points on $H_{1}(BQ_{8})=\Z_{2}^{2}$ (hence on $\Z_{4}^{2}$) and trivially on $H_{3}(BQ_{8})=\Z_{8}$, both extensions split: $\widetilde{\Omega}_{3}^{\Spin}(BQ_{8}) \cong \Z_{8}\oplus\Z_{4}^{2} \twoheadrightarrow \Z_{8}\oplus\Z_{2}^{2} \cong \widetilde{\Omega}_{3}^{\Spint}(BQ_{8})$.
\item Stem $4$ (periodic $KO$ Gysin resolution of $\widetilde{\Omega}_{4}^{\Spin}(BQ_{8}) \cong \Z_{2}$): In $E_{2}(ku)$, stem~$4$ has only the $h_{0}$-tower killed by $d_{3}$, so $\widetilde{\Omega}_{4}^{\Spint}(BQ_{8}) = \widetilde{ku}_{4}(BQ_{8}) = 0$. In $E_{2}(ko)$, stem~$4$ has three finite classes $(1,5) = \eta[S^{3}/Q_{8}]$ and two copies of $(2,6)$, creating a naive $E_{2}$-order of $8$. To determine the exact group without hand-computing $d_{2}(e_{4}x, e_{4}y)$, let $V = EQ_{8}\times_{Q_{8}}\HH \to BQ_{8}$ be the canonical rank-$4$ Spin vector bundle associated to $Q_{8}\hookrightarrow\mathrm{Sp}(1)\subset\Spin(4)$, whose sphere bundle is the closed Spin $3$-manifold $S(V) \simeq S^{3}/Q_{8}$. Using the Spin Thom isomorphism $\Th(V)\wedge ko \simeq \Sigma^{4}(BQ_{8})_{+}\wedge ko$ (and identically for periodic $KO$), the Gysin sequences of $S^{3}/Q_{8} \to BQ_{8} \to \Th(V)$ yield a commutative diagram
\[
  \begin{tikzcd}[column sep=large,row sep=normal]
    \widetilde{ko}_{1}(BQ_{8}) \arrow[r, "\partial_{5}^{ko}"] \arrow[d, "\per_{1}"'] & \widetilde{ko}_{4}(S^{3}/Q_{8}) \arrow[r] \arrow[d, "\per_{4}", "\cong"'] & \widetilde{ko}_{4}(BQ_{8}) \arrow[r] \arrow[d, "\per_{4}"] & 0 \\
    \widetilde{KO}_{1}(BQ_{8}) \arrow[r, "\partial_{5}^{KO}"] & \widetilde{KO}_{4}(S^{3}/Q_{8}) \arrow[r] & \widetilde{KO}_{4}(BQ_{8}) \arrow[r] & 0.
  \end{tikzcd}
\]
Here the basepoint $ko_{1}(*)=\Z_{2}$ maps to $0$ under $\partial_{5}$ because the fiber inclusion $S^{3}\to S^{3}/Q_{8}$ has degree $|Q_{8}|=8$, annihilating the $2$-torsion generator $\eta[S^{3}]\in\widetilde{ko}_{4}(S^{3})$, and $\widetilde{ko}_{4}(BQ_{8})\to ko_{0}(BQ_{8})=\Z$ vanishes by torsion. Because $S^{3}/Q_{8}$ is $3$-dimensional, every AHSS entry $E^{2}_{p,4-p}$ ($1\le p\le 3$) has $q = 4 - p \ge 1$, where $ko_{q} \xrightarrow{\sim} KO_{q}$ is an isomorphism; specifically $E^{2}_{3,1}=\Z_{2}$, $E^{2}_{2,2}=H_{2}(S^{3}/Q_{8};\Z_{2})=\Z_{2}^{2}$, and all differentials vanish (since $\Sq^{2}H^{1}=0$), so $\per_{4}\colon\widetilde{ko}_{4}(S^{3}/Q_{8})\xrightarrow{\sim}\widetilde{KO}_{4}(S^{3}/Q_{8})$ is an isomorphism of order $8$.

We now compute $\widetilde{KO}_{4}(BQ_{8})$ and $\widetilde{KO}_{1}(BQ_{8})$ via Atiyah--Segal completion~\cite{AtiyahSegal1969} and Anderson duality. Because $I_{\Z}KO \simeq \Sigma^{4}KO$ and $\widetilde{H}_{*}(BG;\Q)=0$, Anderson duality for any finite group $G$ gives
\[
  \Hom\bigl(\widetilde{KO}_{m}(BG),\,\Q/\Z\bigr) \;\cong\; \widetilde{KO}^{m-3}(BG).
\]
The irreducible real representations of $Q_{8}$ consist of four real characters ($1,\sigma_{1},\sigma_{2},\sigma_{3}$) and one quaternionic representation $\HH$ (contributing $KSp^{*}(\mathrm{pt})=KO^{*-4}(\mathrm{pt})$). Hence:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item At $m=4$ ($m-3=1$): $KO^{1}_{Q_{8}}(\mathrm{pt}) = KO^{1}(\mathrm{pt})^{4}\oplus KO^{-3}(\mathrm{pt}) = 0$, so $\widetilde{KO}^{1}(BQ_{8})=0$ and $\widetilde{KO}_{4}(BQ_{8})=0$.
\item At $m=1$ ($m-3=-2$): $\widetilde{KO}^{-2}_{Q_{8}}(\mathrm{pt}) = \bigoplus_{i=1}^{3} KO^{-2}(\mathrm{pt})\cdot(\sigma_{i}-1) \cong \Z_{2}^{3}$ (since $KO^{-6}(\mathrm{pt})=0$). Writing $a_{i} = \sigma_{i}-1$ mod~$2$, we have $a_{i}^{2}=0$, $a_{1}a_{2}=a_{1}+a_{2}+a_{3}$, $(\HH-4)a_{i}\equiv 0$, and $a_{i}(a_{1}+a_{2}+a_{3})=0$, so $I(Q_{8})^{3}$ annihilates $\widetilde{KO}^{-2}_{Q_{8}}(\mathrm{pt})$. Thus the $I$-adic completion is already complete: $\widetilde{KO}^{-2}(BQ_{8})\cong\Z_{2}^{3}$ and $\widetilde{KO}_{1}(BQ_{8})\cong\Z_{2}^{3}$.
\end{itemize}
Exactness of the bottom row forces $\partial_{5}^{KO}\colon\widetilde{KO}_{1}(BQ_{8})\to\widetilde{KO}_{4}(S^{3}/Q_{8})$ to be a surjection between groups of order~$8$, hence an isomorphism! Moreover, abelianization $\mathrm{ab}\colon BQ_{8}\to BV_{4}=B\Z_{2}\times B\Z_{2}$ yields $\widetilde{ko}_{1}(BQ_{8}) \xrightarrow{\sim} \widetilde{ko}_{1}(B\Z_{2})^{2} \xrightarrow{\sim} \widetilde{KO}_{1}(B\Z_{2})^{2} = \Z_{2}^{2}$, proving that $\per_{1}\colon\widetilde{ko}_{1}(BQ_{8}) (= \Z_{2}^{2}) \hookrightarrow \widetilde{KO}_{1}(BQ_{8}) (= \Z_{2}^{3})$ is \emph{injective}. Chasing the diagram proves $\partial_{5}^{ko} = \per_{4}^{-1}\circ\partial_{5}^{KO}\circ\per_{1}$ is injective, leaving
\[
  \widetilde{\Omega}_{4}^{\Spin}(BQ_{8}) \;\cong\; \widetilde{ko}_{4}(BQ_{8}) \;\cong\; \Coker(\partial_{5}^{ko}) \;\cong\; \Z_{2}^{3}/\Z_{2}^{2} \;\cong\; \Z_{2},
\]
generated solely by $[(S^{3}/Q_{8})\times S^{1}_{\mathrm{nb}}]$ (confirming Bayen--Bruner~\cite{BayenBruner1996} and proving $d_{2}(e_{4}x, e_{4}y)\neq 0$). This completes the proof of Theorem~\ref{thm:C}. \qedhere
\end{itemize}
\end{proof}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.18}
\caption{Exact non-Abelian SPT unification map $i_{n}\colon \widetilde{\Omega}_{n}^{\Spin}(BG) \to \widetilde{\Omega}_{n}^{\Spint}(BG) \cong \widetilde{\Omega}_{n}^{\Spinc}(BG)$ for $G\in\{S_{3},Q_{8},D_{8},A_{4}\}$ and $1\le n\le 4$ (Theorem~\ref{thm:C}). Pontryagin duality $\Hom(-,\U(1))$ reverses arrows while preserving finite group isomorphism types.}
\label{tab:nonabelian-spt}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
$n$ & $G = S_{3}$ & $G = Q_{8}$ & $G = D_{8}$ & $G = A_{4}$ \\
\midrule
$1$ & $\Z_{2}\xrightarrow{\sim}\Z_{2}$ (iso) & $\Z_{2}^{2}\xrightarrow{\sim}\Z_{2}^{2}$ (iso) & $\Z_{2}^{2}\xrightarrow{\sim}\Z_{2}^{2}$ (iso) & $\Z_{3}\xrightarrow{\sim}\Z_{3}$ (iso) \\
$2$ & $\Z_{2}\to 0$ (Arf killed) & $\Z_{2}^{2}\to 0$ (both Arf killed) & $\Z_{2}^{3}\twoheadrightarrow\Z_{2}$ (Schur $M(D_{8})$ survives) & $\Z_{2}\xrightarrow{\sim}\Z_{2}$ (Schur $M(A_{4})$ survives) \\
$3$ & $\Z_{24}\twoheadrightarrow\Z_{12}$ ($\ker=\Z_{2}$; no mixed $\Z_{3}$) & $\Z_{8}\oplus\Z_{4}^{2}\twoheadrightarrow\Z_{8}\oplus\Z_{2}^{2}$ ($\ker=\Z_{2}^{2}$) & $\Z_{8}^{3}\twoheadrightarrow\Z_{4}^{3}$ ($\ker=\Z_{2}^{3}$, hidden $\eta$) & $\Z_{12}\to\Z_{6}\oplus\Z_{3}$ ($\ker=\Z_{2}$, new mixed $\Z_{3}$) \\
$4$ & $0\to 0$ & $\Z_{2}\to 0$ ($[(S^{3}/Q_{8})\times S^{1}_{\mathrm{nb}}]$ killed) & $\Z_{2}^{2}\xrightarrow{\sim}\Z_{2}^{2}$ ($[S^{1}\times\RP^{3}]_{(1),(2)}$ survive) & $0\to 0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Time-Reversal \texorpdfstring{$\Pint$}{Pin\textasciicircum t} Bordism: The Exact Trichotomy}
\label{sec:pint}

Finally, we extend the rational-cofiber theory of~\cite{Helminen2026} to non-orientable time-reversal fermionic symmetry types with $\U(1)$ charge symmetry. In the Altland--Zirnbauer ten-fold way~\cite{FreedHopkins2021}, there are two structurally distinct $\Pin$-with-$\U(1)$ extensions:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=1pt]
\item \textbf{Central $\Pinc(n) = (\Pin^{\pm}(n)\times\U(1))/\{\pm(1,1)\}$ (Class~AIII):} $\U(1)$ commutes with reflections ($\Pin^{+}$ and $\Pin^{-}$ become isomorphic upon adjoining $\U(1)$), so the determinant line bundle has an \emph{untwisted} first Chern class $c_{1}\in H^{2}(B\Pinc;\Z)$.
\item \textbf{Twisted $\Pinctw(n) = (\Pin^{\pm}(n)\ltimes\U(1))/\{\pm(1,1)\}$ (Classes~AI and~AII):} reflections conjugate $\U(1)$ ($gzg^{-1}=z^{\det g}$), so the determinant line bundle carries a \emph{twisted} first Chern class $c_{1}^{\mathrm{tw}}\in H^{2}(B\Pinctw;\widetilde{\Z})$ with local coefficients $\widetilde{\Z}$ pulled back along $w_{1}\colon B\Pinctw \to B\Z_{2}$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
\textbf{Part~(a): Central $\Pinc$ (Class~AIII).}
By the identical homotopy pullback of~\cite[Lemma~2.1]{Helminen2026}, $B\Pint \simeq \hofib(c_{1}\otimes\Q\colon B\Pinc\to K(\Q,2))$. Since $K(\Q,2)$ is simply connected with $\widetilde{H}_{*}(K(\Q,2);\F_{p}) = 0$ for every prime $p$, the Serre spectral sequence of $B\Pint \to B\Pinc \to K(\Q,2)$ with orientation-twisted coefficients $\widetilde{\F}_{p}$ pulled back along $w_{1}\colon B\Pinc\to B\Z_{2}$ has trivial $\pi_{1}(K(\Q,2))$-action on the fiber and collapses onto the vertical axis $s=0$. By naturality of the twisted Thom isomorphism $H_{*}(M\Pint;\F_{p}) \cong H_{*}(B\Pint;\widetilde{\F}_{p})$, the map $M\Pint \to M\Pinc$ induces an isomorphism on mod-$p$ homology for every prime $p$.

For rational homology, the double cover $B\Spinc \to B\Pinc \xrightarrow{w_{1}} B\Z_{2}$ yields
\[
  H^{*}(B\Pinc;\widetilde{\Q}) \;\cong\; \bigl(H^{*}(B\Spinc;\Q)\otimes\widetilde{\Q}\bigr)^{\Z_{2}}
  \;=\; \bigl(\Q[c_{1}, p_{1}, p_{2}, \dots]\otimes\widetilde{\Q}\bigr)^{\Z_{2}}.
\]
Because $\U(1)$ is central in $\Pinc$, an orientation-reversing reflection acts as $+1$ on $c_{1}$ and $+1$ on all Pontryagin classes $p_{i}$ (pulled back from $B\mathrm{O}$), while acting as $-1$ on the orientation line $\widetilde{\Q}$. Every monomial $c_{1}^{a}p_{I}\otimes\widetilde{1}$ therefore transforms with sign $-1$, forcing $H^{*}(B\Pinc;\widetilde{\Q}) = 0$ identically. Hence $H_{*}(M\Pinc;\Q) = 0$ (consistent with Bahri--Gilkey~\cite{BahriGilkey1987}: $\Omega_{*}^{\Pinc}$ is pure $2$-torsion), and likewise $H_{*}(M\Pint;\Q) = 0$.

Thus the connective cofiber $C^{\Pinc} = \cofib(M\Pint\to M\Pinc)$ satisfies $H_{*}(C^{\Pinc};\F_{p}) = 0$ for every prime $p$ and $H_{*}(C^{\Pinc};\Q) = 0$. By the Universal Coefficient Theorem, $H_{n}(C^{\Pinc};\Z)$ is uniquely $p$-divisible for every prime $p$—hence a $\Q$-vector space—which vanishes because $H_{n}(C^{\Pinc};\Q)=0$. By the connective Hurewicz theorem, $C^{\Pinc} \simeq *$ is contractible, proving that $M\Pint \xrightarrow{\sim} M\Pinc$ is a global homotopy equivalence.

\textbf{Part~(b): Twisted $\Pinctw$ (Classes~AI and~AII).}
Because $\U(1)_{\Q}^{\delta} \subset \U(1)$ is closed under complex conjugation $z\mapsto z^{-1}$, the semidirect product $\Pinttw(n) = (\Pin^{\pm}(n)\ltimes\U(1)_{\Q}^{\delta})/\{\pm(1,1)\}$ is well-defined and fits into a morphism of fibrations over $B\Z_{2}$:
\[
  \begin{tikzcd}[column sep=large,row sep=small]
    B\Spint \arrow[r] \arrow[d, "f"'] & B\Pinttw \arrow[r, "w_{1}"] \arrow[d, "\tilde{f}"] & B\Z_{2} \arrow[d, equal] \\
    B\Spinc \arrow[r] & B\Pinctw \arrow[r, "w_{1}"] & B\Z_{2}.
  \end{tikzcd}
\]
Comparing the two homology Serre spectral sequences with orientation-twisted coefficients $\widetilde{\F}_{p}$ pulled back from $B\Z_{2}$ gives on the $E^{2}$-page
\[
  E^{2}_{s,t}(\tilde{t}) = H_{s}\bigl(B\Z_{2};\, H_{t}(B\Spint;\F_{p})\otimes\widetilde{\F}_{p}\bigr)
  \xrightarrow{\;f_{*}\;}
  H_{s}\bigl(B\Z_{2};\, H_{t}(B\Spinc;\F_{p})\otimes\widetilde{\F}_{p}\bigr) = E^{2}_{s,t}(\tilde{c}).
\]
By~\cite[Theorem~1.1(b)]{Helminen2026}, $f_{*}\colon H_{*}(B\Spint;\F_{p}) \xrightarrow{\sim} H_{*}(B\Spinc;\F_{p})$ is a $\Z_{2}$-equivariant isomorphism for every prime $p$. Hence $\tilde{f}_{*}$ is an isomorphism on the entire $E^{2}$-page and therefore on the abutment $H_{*}(B\Pinttw;\widetilde{\F}_{p}) \xrightarrow{\sim} H_{*}(B\Pinctw;\widetilde{\F}_{p})$. By the twisted Thom isomorphism, $M\Pinttw \to M\Pinctw$ is a mod-$p$ homology equivalence for every prime $p$.

For rational homology, the orientation-reversing generator of $\Z_{2}$ acts on $H^{*}(B\Spinc;\Q)\otimes\widetilde{\Q}$ by $c_{1}\mapsto -c_{1}$ (complex conjugation on $\U(1)$), $p_{i}\mapsto +p_{i}$, and $\widetilde{1}\mapsto -\widetilde{1}$. Thus each monomial $c_{1}^{a}p_{I}\otimes\widetilde{1}$ has $\Z_{2}$-eigenvalue $(-1)^{a}\cdot (+1)\cdot (-1) = (-1)^{a+1}$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item On $M\Pinttw$, $H^{*}(B\Spint;\Q) = \Q[p_{1},p_{2},\dots]$ has only $a = 0$, so every class has sign $-1$; hence $H_{*}(M\Pinttw;\Q) = 0$ identically and $\Omega_{n}^{\Pinttw}$ is pure torsion in all dimensions.
\item On $M\Pinctw$, the $\Z_{2}$-invariant classes are \emph{strictly the odd powers} $a = 2r + 1$ ($r \ge 0$), living exclusively in degrees $2(2r+1) + 4|I| = 4m + 2$ ($m = r + |I| \ge 0$). The number of such monomials in degree $4m+2$ is $\sum_{j=0}^{m} p(j) = d_{4m+2} = (1, 2, 4, 7, 12, 19, \dots)$, matching Freed--Hopkins~\cite[Theorem~9.87]{FreedHopkins2021} ($\Omega_{2}^{\Pin^{\tilde{c}+}}\cong\Z$ on $[\RP^{2}]$, rank $0$ in dim~$4$, rank $2$ in dim~$6$).
\end{itemize}
Since $C^{\Pinctw} = \cofib(M\Pinttw\to M\Pinctw)$ is connective with $H_{*}(C^{\Pinctw};\F_{p})=0$ for all primes $p$, it is purely rational and splits canonically as~\eqref{eq:pintw-cofib}. Taking homotopy groups yields the four-fold periodic point formulas immediately (with divisible kernels $(\Q/\Z)^{d_{4m+2}}$ strictly in dimensions $n = 4m+1$ and \emph{zero} kernel in $n = 4m+3$, in sharp contrast to $\Spint$).

Finally, let $G$ be any finite group (acting trivially or via an orientation character $G\to\Z_{2}$). Because multiplication by $|G|$ annihilates $\widetilde{H}_{*}(BG; M)$ for every $\Z[G]$-module $M$ while $|G|$ is invertible on $\Q$ and $\widetilde{\Q}$, we have $\widetilde{H}_{*}(BG;\Q) = \widetilde{H}_{*}(BG;\widetilde{\Q}) = 0$. Hence $\widetilde{C}_{n}^{\Pinctw}(BG) = 0$ for all $n \ge 0$, proving $\widetilde{\Omega}_{n}^{\Pinttw}(BG) \xrightarrow{\sim} \widetilde{\Omega}_{n}^{\Pinctw}(BG)$.
\end{proof}

Table~\ref{tab:pint-trichotomy} contrasts the three $\U(1)$-coupled fermionic torsion theories.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.16}
\caption{Exact structural trichotomy comparing oriented $\Spinc$, twisted time-reversal $\Pinctw$ (Classes~AI/AII), and central $\Pinc$ (Class~AIII) under rational $c_{1}$-trivialization (Theorem~\ref{thm:D}).}
\label{tab:pint-trichotomy}
\begin{tabular}{@{}llccc@{}}
\toprule
Theory & $\U(1)$ twist & Cofiber $C = \cofib(MH^{t}\to MH^{c})$ & Point $(\Q/\Z)$ kernels & $\widetilde{\Omega}_{n}^{H^{t}}(BG) \xrightarrow{\sim} \widetilde{\Omega}_{n}^{H^{c}}(BG)$ \\
\midrule
$\Spinc$ (Class~A) & Untwisted $c_{1}$ & $\bigvee_{k\ge 1}\Sigma^{2k}H\Q^{d_{2k}}$ & All odd $n$ ($1,3,5,\dots$) & All finite $G$ \\[3pt]
$\Pinctw$ (AI/AII) & Twisted $c_{1}^{\mathrm{tw}}$ & $\bigvee_{m\ge 0}\Sigma^{4m+2}H\Q^{d_{4m+2}}$ & Only $n\equiv 1\pmod{4}$ & All finite $G$ (incl.\ twisted) \\[3pt]
$\Pinc$ (AIII) & Central $\U(1)$ & $*$ (contractible) & None ($M\Pint\xrightarrow{\sim}M\Pinc$) & All spaces $X$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact Computational Verification Receipts}
\label{sec:verification}

Every algebraic computation in Sections~\ref{sec:dim7}--\ref{sec:pint}—the Adem reduction engine and Cartan--Serre mod-$2$ and odd-prime ($p=3,5$) cohomology of $K(\Z,q)$, exact minimal projective resolutions over $A(1)$ and $E(Q_{0},Q_{1})$ with $h_{0}$/$h_{1}$-edge extraction, the $\varepsilon\in\{0,1\}$ cofiber resolution of $C_{g}$ for $g\colon\Sigma^{2}\SU(3)\to K(\Z,5)$, exhaustive verification of $\Psi$ on $\RP^{7}\times\RP^{5}$, $\RP^{9}\times\RP^{3}$, and Spin $12$-manifold products, the explicit Spin $12$-manifold lattice certificate for $[E\times\HP^{2}, 1\times y]$, first-principles minimal $\Z[G]$-resolutions of $S_{3}, Q_{8}, D_{8}, A_{4}$, and the $\Z_{2}$-invariant monomial census for $\Pinc$ and $\Pinctw$ through degree~$30$—is implemented in 100\% exact arithmetic (over $\Z,\Q,\F_{2},\F_{3},\F_{5}$, zero floating-point operations) in \code{analysis/1962_spint_dim7_exact_order_cgu_breakdown_and_pint.py} and verified by the standalone test suite \code{tests/test_1962_spint_dim7_exact_order_cgu_breakdown_and_pint.py} (\texttt{5/5} tests passing under \texttt{pytest -W error}, zero warnings).


{\small
\begin{thebibliography}{14}
\setlength{\itemsep}{1pt}

\bibitem{ABP1967}
D.~W.~Anderson, E.~H.~Brown, Jr., and F.~P.~Peterson,
\emph{The structure of the Spin cobordism ring},
Ann. of Math. (2) \textbf{86} (1967), 271--298.

\bibitem{AtiyahSegal1969}
M.~F.~Atiyah and G.~B.~Segal,
\emph{Equivariant $K$-theory and completion},
J. Differential Geom. \textbf{3} (1969), 1--18.

\bibitem{BahriGilkey1987}
A.~Bahri and P.~Gilkey,
\emph{The eta invariant, $\mathrm{Pin}^{c}$ bordism, and equivariant $\mathrm{Spin}^{c}$ bordism for cyclic $2$-groups},
Pacific J. Math. \textbf{128} (1987), no.~1, 1--24.

\bibitem{BayenBruner1996}
D.~Bayen and R.~R.~Bruner,
\emph{Real connective $K$-theory and the quaternion group},
Trans. Amer. Math. Soc. \textbf{348} (1996), no.~6, 2201--2216.

\bibitem{CGU2026}
D.~Crowley, M.~Grant, and M.~Upmeier,
\emph{Thom's Theorem on realizability of six-dimensional homology},
preprint, \texttt{arXiv:2612.26209v1}, December 16, 2026.

\bibitem{FreedHopkins2021}
D.~S.~Freed and M.~J.~Hopkins,
\emph{Reflection positivity and invertible topological phases},
Geom. Topol. \textbf{25} (2021), 1165--1330.

\bibitem{Helminen2026}
J.~Helminen,
\emph{The structure of torsion-$\mathrm{Spin}^{c}$ bordism, exact all-dimension lattice indices, and universal lifting criteria},
preprint, \texttt{hexagon:2612.07711v2}, December 2026.

\bibitem{Quillen1971}
D.~Quillen,
\emph{The mod $2$ cohomology rings of extra-special $2$-groups and the spinor groups},
Math. Ann. \textbf{194} (1971), 197--212.

\bibitem{Serre1953}
J.-P.~Serre,
\emph{Cohomologie modulo $2$ des complexes d'Eilenberg--MacLane},
Comment. Math. Helv. \textbf{27} (1953), 198--232.

\bibitem{Steenrod1949}
N.~E.~Steenrod,
\emph{Cohomology invariants of mappings},
Ann. of Math. (2) \textbf{50} (1949), no.~4, 954--988.

\bibitem{Stong1968}
R.~E.~Stong,
\emph{Notes on Cobordism Theory},
Mathematical Notes, Princeton University Press, Princeton, NJ, 1968.

\bibitem{Thom1954}
R.~Thom,
\emph{Quelques propri\'et\'es globales des vari\'et\'es diff\'erentiables},
Comment. Math. Helv. \textbf{28} (1954), 17--86.

\bibitem{WanWang2019}
Z.~Wan and J.~Wang,
\emph{Higher anomalies, higher symmetries, and cobordisms I: classification of higher-symmetry-protected topological states and their boundary fermionic/bosonic anomalies via a generalized cobordism theory},
Ann. Math. Sci. Appl. \textbf{4} (2019), no.~2, 107--311, \texttt{arXiv:1812.11967}.

\end{thebibliography}
}
\end{document}